\documentclass[10pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[letterpaper,textwidth=6.55in,textheight=8.95in,centering,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\title{Uniform bounds for classes of curve correspondences}
\author{Axiom Math}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\PSU}{PSU}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\len}{len}
\newcommand{\Fpr}{F_{\rm pr}}
\newcommand{\perf}{{\rm perf}}
\setlist{nosep,leftmargin=*}
\allowdisplaybreaks[2]
\begin{document}
\begin{abstract}
We prove that if finitely many separable correspondences on a smooth projective curve of genus $g$ in characteristic $p>0$ generate equivalence classes of bounded size, then the class of a generic point has at most $C(1+g)^{1+\varepsilon}$ points for every $\varepsilon>0$. Here $C$ depends only on $p$, $\varepsilon$, the total degree of the correspondences and the degree of a field of definition over a purely transcendental extension of the prime field. The bound becomes linear in $g$ when a simple group attached to the monodromy of the classes has bounded rank, and in every characteristic we give bounds with explicit exponents. This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $X$ be a smooth projective connected curve over an algebraically closed field $k$. A finite set of correspondences on $X$ generates an equivalence relation on its points, under which two points are equivalent when a chain of correspondences joins them. If the classes have bounded size, the class of a generic point has some finite size $n$, and the classes are the fibres of a separable map of degree $n$ from $X$ to another curve. The orbits of a finite group of automorphisms are classes of this kind, and then $n$ is the order of the group. We ask how large $n$ can be in terms of the genus $g$ of $X$ when the degrees of the correspondences and the arithmetic of a field of definition are fixed.

The arithmetic of the field of definition must enter. Over an algebraic closure of a finite field every nonzero scalar $\zeta$ has finite order, and the relation $x\sim\zeta x$ on the projective line has generic class of size equal to that order, which is unbounded as $\zeta$ varies. In positive characteristic the automorphism groups of curves can moreover be large compared with the genus.

\subsection{Growth with the genus}
Let $\chi$ be $0$ or a prime $p$, let $\Fpr$ be the prime field of characteristic $\chi$, and let $K$ be a field of total degree at most $a$ over $\Fpr(\mathbf t)$ for a finite transcendence basis $\mathbf t$. Write $k=\overline K$ and let $K^\perf$ be the perfect closure, with $K^\perf=K$ in characteristic zero. Let $X/k$ be a smooth projective connected curve of genus $g$. Take a finite set of distinct integral curves in $X\times X$ other than the diagonal, closed under transposition, such that both projections from the normalization of each are finite and separable. Assume that $X$ and this set of curves descend to $K^\perf$, and let $d\ge2$ bound the sum of the degrees of the first projections. There are no extra pairs of identified points. Two points of $X$ over an algebraically closed extension of $k$ are joined when they are the two images of a point of one of the normalized curves, and a class is a connected component of the resulting graph. Write $n$ for the size of the class of a geometric generic point.

\begin{theorem}\label{thm:intro-growth}
Suppose that $n$ is finite. Then every class has at most $n$ points. In characteristic $p>0$, for every $\varepsilon>0$,
\[
 n\ll_{p,a,d,\varepsilon}(1+g)^{1+\varepsilon}.
\]
\end{theorem}

The exponent cannot be replaced by $1$. For every prime $p$ there are examples over $\mathbb F_p$ with $a=1$, $d=3$ and $g\to\infty$ in which $\log_p(n/g)=\sqrt{\log_p g}+O_p(1)$ \cite[Corollary~6.3]{companion-automorphisms}, so that $n/g$ is not bounded by any fixed power of $\log g$. The dependence on $p$ is necessary already in genus zero: for odd $p$ the graphs of $x\mapsto x+1$ and $x\mapsto x-1$ on $\mathbb P^1$ over $\mathbb F_p$ have $a=1$ and $d=2$, and the generic class is the translate $x+\mathbb F_p$, of size $p$.

When the curves in $X\times X$ are the graphs of at most $d$ automorphisms defined over $K$, forming a set closed under inversion, the classes are the orbits of the group $G_0$ that they generate and $n=|G_0|$. Theorem~\ref{thm:intro-growth} therefore gives $|G_0|\ll_{p,a,d,\varepsilon}(1+g)^{1+\varepsilon}$ for groups of automorphisms with boundedly many generators. The curves of \cite[Theorems~1.2 and~6.1]{companion-automorphisms} with rational deck groups $\PGL_r(q)$ over $\mathbb F_q$, for fixed $q$ and $r\to\infty$, are of this kind: for $r\ge5$ three symmetric deck moves generate the classes, and the group order is asymptotic to $2\sqrt q\,g\,q^{\sqrt{\log_q g}}$.

To state the linear bound we describe the group that governs the classes. In the finite case the classes are the fibres of a separable map $X\to Q$ of degree $n$. The Galois group $G$ of its normal closure $Y\to Q$ acts on the generic class, viewed as the set of embeddings of $k(X)$ into $k(Y)$ over $k(Q)$, and we mark the inclusion. Every automorphism of $k$ over $K$ lifts to a semilinear automorphism of $Y$ normalizing $G$ that fixes the marked embedding, and we call these the marked lifts. Consider descending chains from $G$ to $1$ in which every term is normal in $G$ and invariant under the marked lifts, and choose such a chain that cannot be refined. At the first term with more than $T=T_p(a,d)$ orbits, an explicit integer, pass to the faithful action of $G$ on these orbits. We call this passage a \emph{crossing}. The image of the preceding term is a power $S^\kappa$ of a finite simple group $S$.

\begin{theorem}\label{thm:intro-rank}
In characteristic $p>0$, suppose that $T<n<\infty$. If at one crossing $S$ is cyclic of prime order, sporadic, alternating of degree at most $r_*$, or of Lie type of absolute rank at most $r_*$, then
\[
 n\ll_{p,a,d,r_*}1+g,\qquad \frac{2g(W)-2}{|J|}\gg_{p,a,d,r_*}1,
\]
where $J$ is the faithful group at that crossing and $W$ is the quotient of $Y$ by the full kernel of $G$ on the orbits.
\end{theorem}

For $n\le T$ the size bound is automatic. The rank of $S$, rather than the size of wild inertia, decides whether the growth is linear. For each prime $p$ and each $r\ge3$ there are Galois covers of $\mathbb P^1$ over $\mathbb F_p$ with rational deck group $\PGL_r(q)$ for infinitely many powers $q$ of $p$, whose genus is of the order of $q^{r^2-1}$, whose fibres are the classes of at most four symmetric deck moves, and whose wild inertia at the zeros of $x^{p^2}-x$ is nonabelian of order $\gg_{p,r}q$ \cite[Theorems~1.3 and~12.1]{companion-automorphisms}. At any fixed threshold at least $p-1$ their crossings eventually retain the regular action and the factor $\PSL_r(q)$, so the linear order in Theorem~\ref{thm:intro-rank} is attained while the wild inertia grows. The superlinear examples after Theorem~\ref{thm:intro-growth} have deck groups $\PGL_r(q)$ of growing rank $r$ over a fixed finite field.

In every characteristic we also obtain bounds with explicit exponents.

\begin{theorem}\label{thm:intro-effective}
Under the same assumptions, a finite $n$ satisfies
\[
 n\le C\begin{cases}
 (1+g)(1+\log(2+g))^2 &\text{in characteristic zero},\\
 (1+g)^{5/3}&\text{in characteristic two},\\
 (1+g)^{7/4}&\text{in characteristic three},\\
 (1+g)^{8/5}&\text{in characteristic }p\ge5,
 \end{cases}
\]
where $C$ is computable from the characteristic, $a$ and $d$.
\end{theorem}

Theorems~\ref{thm:intro-growth} and~\ref{thm:intro-rank} are special cases of Theorem~\ref{thm:uniform}, which applies to every crossing reached from an invariant starting partition and gives lower bounds for the normalized genus there. Theorem~\ref{thm:intro-effective} follows from Theorem~\ref{thm:effective}, which gives integer bounds in terms of $g$ and the total degree $R$ of the differents of the correspondences. The explicit exponents serve a different purpose from the asymptotic exponent of Theorem~\ref{thm:intro-growth}. Together with the radius test of \cite[Proposition~2.4]{companion-decision}, the integer bound decides finiteness for correspondences given by explicit equations (Section~\ref{sec:constants}).

\subsection{Method of proof}
The starting point is a comparison of genera along paths. In the normal closure, a path in the generic class is a sequence of embeddings of $k(X)$, and the fields generated by adjacent embeddings are the function fields of the normalized correspondences. Comparing their differents bounds $n(2g(W)-2)/|J|$ by $2g-2$ plus $R$ times the square of the logarithm of the order of a vertex stabilizer, even after passing to the much smaller graph at a crossing. A bound for $n$ thus reduces to two estimates at the crossing: an upper bound for the vertex stabilizer and a lower bound for the normalized genus $(2g(W)-2)/|J|$.

The stabilizer is bounded in terms of the valency and the rank of $S$, independently of the multiplicity $\kappa$, and the arithmetic symmetries fixing the marked embedding bound $|J|$ by $T$ when $W$ has genus zero or one \cite{companion-decision}. For the normalized genus, a subgroup supported on few coordinates of a simple factor of large rank has a large centralizer, which gives a bound polynomial in the number of vertices \cite{companion-decision}. At bounded rank the problem is local. In cross characteristic the wild inertia groups are monomial in a representation of bounded dimension, which restricts the local contributions to the genus to a finite set of rationals minus boundedly many unit fractions. In defining characteristic we construct at each branch point a linear descent datum of bounded size. The logarithmic Taylor criterion and the descending chain condition of \cite{companion-taylor} then show that the local contributions lie in a set of real numbers with the descending chain condition, so that a positive normalized genus is bounded away from zero. This gives the linear bound at bounded rank, and balancing it against the large-rank estimate gives the exponent $1+\varepsilon$.

The chain condition gives no numerical value. For the effective bounds we replace it at large field size by a tame cyclic quotient of a parabolic subgroup, whose index is controlled by root counts. The exponents $5/3$, $7/4$ and $8/5$ come from the worst ratio of the number of positive roots removed by a parabolic to the dimension of the group, which is attained for the unitary groups in three variables and for the Suzuki and Ree groups.

\subsection{Relation to previous work}
For separable self-correspondences, Bella\"iche \cite[Theorem~2.2.1]{Be} relates uniform finiteness of the classes to the existence of a nonconstant invariant rational function. The companion paper \cite{companion-decision} decides finiteness and computes an affirmative bound for the class size from equations. That bound \cite[Proposition~6.5]{companion-decision} comes from the order bound $(6U)^{25U^2}$ for automorphism groups of curves of genus at most $U$ \cite[Lemma~6.4]{companion-decision}, and it grows faster than exponentially in $g$. The group-theoretic and path estimates proved there are the common input of both papers. The lower bounds for normalized genera at bounded rank, which give polynomial growth, are new here. Stichtenoth, C.~Xing and Z.~Xing prove linear bounds for restricted groups of automorphisms of curves over finite fields and conjecture a linear bound in general \cite[Conjecture~7.1]{SXX}. The examples of \cite{companion-automorphisms} disprove this, and Theorem~\ref{thm:intro-growth} shows that for boundedly generated groups the order exceeds the genus by at most a factor $(1+g)^{\varepsilon}$. The local chain condition is proved in \cite{companion-taylor} by the basis method of Ritt and Raudenbush \cite{RR}.

\subsection{Organization}
Section~\ref{sec:prelim} collects the conventions on differents and inertia groups and the results of \cite{companion-decision} on graphs and groups that we use. Section~\ref{sec:lie} contains the calculations with parabolic subgroups of finite groups of Lie type. Section~\ref{sec:crossings} states Theorem~\ref{thm:uniform} and constructs the class map, the crossings and the path comparison. Section~\ref{sec:bounded-rank} proves the lower bound for the normalized genus at bounded rank, and Section~\ref{sec:proof-uniform} completes the proof of Theorem~\ref{thm:uniform}. Sections~\ref{sec:effective}--\ref{sec:constants} prove the effective bounds of Theorem~\ref{thm:effective}. Logarithms written $\log$ are to base two.

\section{Preliminaries}\label{sec:prelim}

We fix conventions on curves and differents, describe the local contributions of inertia groups to the genus, and recall the results of \cite{companion-decision} on graphs and groups that we use.

\subsection{Curves and differents}
We use the correspondence between smooth projective curves over an algebraically closed field and their function fields \cite[I, Corollary~6.12 and its construction]{H}, and we let a field automorphism act on the curve by inverse pullback. For a finite group $G_0$ acting faithfully on a smooth projective connected curve $V$ put
\[
 \delta(V,G_0)\coloneqq\frac{2g(V)-2}{|G_0|},
\]
and call it the \emph{normalized genus} of the action.
For a finite separable morphism $V'\to V$ of smooth projective curves we use the Riemann--Hurwitz formula
\[
 2g(V')-2=\deg(V'/V)(2g(V)-2)+\deg\mathfrak D_{V'/V},
\]
where $\mathfrak D_{V'/V}$ is the different. The map of differential line bundles is generically nonzero by separability, its order at a point is the order of the derivative of a local parameter downstairs with respect to one upstairs, and this derivative generates the local different by Lemma~\ref{lem:different}. Canonical divisors have degree $2g-2$ by Riemann--Roch, and the chain rule gives the tower rule for differents. The class maps, their Galois closures and all group quotients below are separable, the last by the fixed-field theorem.

\begin{lemma}\label{lem:different}
Let $F_0=k((t))$ and let $F'/F_0$ be a finite separable totally ramified extension of degree $N_0$, so that $F'=k((\pi))$ for a uniformizer $\pi$. Let $\Omega$ be the minimal polynomial of $\pi$ over $F_0$, and let $\tilde t\in k[[Z]]$ be the power series with $\tilde t(\pi)=t$. Then $\mathcal O_{F'}=\mathcal O_{F_0}[\pi]$, and the different of $F'/F_0$ is generated by $\Omega'(\pi)$ and by $\tilde t'(\pi)$.
\end{lemma}

\begin{proof}
The valuations of $1,\pi,\ldots,\pi^{N_0-1}$ are distinct modulo $N_0$, so the valuation of $\sum_iy_i\pi^i$ with $y_i\in F_0$ is the minimum of the valuations of its terms. These powers therefore form a basis of $F'$ over $F_0$ and an integral basis. For a polynomial $y$ of degree less than $N_0$, Lagrange interpolation at the distinct roots of $\Omega$ gives $\Tr_{F'/F_0}(y(\pi)/\Omega'(\pi))=[Z^{N_0-1}]y$. Reducing modulo the integral monic polynomial $\Omega$, the trace pairing of $\pi^i$ with $\pi^j/\Omega'(\pi)$ for $0\le i,j<N_0$ is integral, zero for $i+j<N_0-1$ and one for $i+j=N_0-1$. Its determinant is a unit, so the trace dual of $\mathcal O_{F'}$ is $\Omega'(\pi)^{-1}\mathcal O_{F'}$ and the different is $\Omega'(\pi)\mathcal O_{F'}$.

Multiplication by $\pi$ on $\mathcal O_{F'}/t\mathcal O_{F'}$ is nilpotent, so $\Omega\equiv Z^{N_0}$ modulo $t$. Divide $\tilde t(Z)-t$ by $\Omega$ over $\mathcal O_{F_0}$, first modulo $t$ by $Z^{N_0}$ and then correcting the error successively at each power of $t$. By completeness this gives $\tilde t(Z)-t=\Upsilon(Z)\Omega(Z)$ plus a polynomial of degree less than $N_0$. This polynomial vanishes at $\pi$ and is therefore zero, and $\Upsilon$ is a unit because $\tilde t$ has order $N_0$. Differentiating at $\pi$ gives $\tilde t'(\pi)=\Upsilon(\pi)\Omega'(\pi)$.
\end{proof}

Let $G_0$ act faithfully on $V$. Residue fields of closed points are $k$, so the completion of $k(V)$ at a point is Galois over the completion of $k(V)^{G_0}$ with group the stabilizer $I$ of the point, the other points above the same value giving the other factors of the completed tensor product. Let $F$ be this completion, $\pi$ a uniformizer and $v_F$ its normalized valuation. Applying Lemma~\ref{lem:different} to $\Omega=\prod_{\tau\in I}(Z-\tau\pi)$, the normalized different of $F/F^I$ is
\[
 D_I\coloneqq\frac{v_F(\mathfrak D_{F/F^I})}{|I|}=\frac1{|I|}\sum_{1\ne\tau\in I}v_F(\tau\pi-\pi).
\]
There are $|G_0|/|I|$ points above a branch value, so dividing the Riemann--Hurwitz formula by $|G_0|$ gives
\begin{equation}\label{eq:RH}
 \delta(V,G_0)=2g(V/G_0)-2+\sum D_I,
\end{equation}
the sum running over the branch values, with $I$ the stabilizer of a point above each. Every branch value contributes $D_I\ge1-1/|I|\ge1/2$, with equality $D_I=1-1/|I|$ when $I$ is tame.

\subsection{Inertia groups and local contributions}\label{subsec:inertia}
Let $I$ be the stabilizer of a point as above. The leading coefficient of $\tau\pi$ in $\pi$ is the tangent character $I\to k^\times$, with finite cyclic image. Its kernel $P$ is a $p$-group: filtering by the higher coefficients, each successive quotient embeds in $(k,+)$, and the filtration terminates by finiteness. The prime-to-$p$ part of a lift of a generator of the image generates a complement, so $I=P\rtimes C$ with $C$ cyclic of order prime to $p$. Complements are conjugate by $P$. Indeed, induct on $|P|$, dividing by the characteristic elementary abelian subgroup $Z(P)[p]$ of central elements of order dividing $p$ when $P\ne1$. After conjugating modulo $Z(P)[p]$, two complements differ by a cocycle $\mathfrak c:C\to Z(P)[p]$, and summing $\mathfrak c(\tau\tau')=\mathfrak c(\tau)+\tau\mathfrak c(\tau')$ over $\tau'\in C$ gives $\mathfrak c(\tau)=\mathfrak z-\tau\mathfrak z$ for $\mathfrak z=|C|^{-1}\sum_{\tau'}\mathfrak c(\tau')$, which is conjugation by $\mathfrak z$. Let $C'$ be the kernel of the conjugation action of $C$ on $P$. It is central in $I$. Put $\mu=[C:C']$.

\begin{lemma}\label{lem:generators}
If $B\triangleleft P$ is generated by $u_0$ elements and $[P:B]=e$, then $P$ is generated by $u_0+\lceil\log e\rceil$ elements. If $P$ is generated by $u$ elements, then $C/C'$ embeds in $\GL_{u'}(\mathbb F_p)$ for some $u'\le u$, and
\begin{equation}\label{eq:gen-bound}
 \mu\mid\prod_{i=1}^{u'}(p^i-1),\qquad \mu\le p^{u(u+1)/2}.
\end{equation}
\end{lemma}

\begin{proof}
A group of order $e$ is generated by $\lceil\log e\rceil$ elements, since adding an element outside a proper subgroup at least doubles it. Lift such generators of $P/B$ and add generators of $B$.

A maximal proper subgroup of a finite $p$-group is normal of index $p$, since a proper subgroup is strictly contained in its normalizer (count fixed points of its action on cosets modulo $p$). Hence $P/P^p[P,P]$ is elementary abelian of some dimension $u'\le u$, and every set of lifts of a basis generates $P$. The automorphisms of $P$ trivial on this quotient act freely on the set of ordered lifts of a basis, which has $p$-power size, so they form a $p$-group. The group $C/C'$ acts faithfully on $P$ with order prime to $p$, so it embeds in $\GL_{u'}(\mathbb F_p)$, whose order is $p^{u'(u'-1)/2}\prod_{i=1}^{u'}(p^i-1)$.
\end{proof}

\begin{lemma}\label{lem:monomial}
Let $P$ be a finite $p$-group and $\rho$ a representation of $P$ of finite dimension over an algebraically closed field of characteristic $s\ne p$. Then there is a basis whose lines are permuted by $\rho(P)$. The kernel of the action on these lines is abelian.
\end{lemma}

\begin{proof}
Averaging projections gives complete reducibility since $s\ne p$. For each irreducible summand pass to its faithful image $\bar P$ and induct on $|\bar P|$. An abelian image is simultaneously diagonalizable. Otherwise let $B'$ be a maximal abelian normal subgroup of $\bar P$. It is self-centralizing: if $C_{\bar P}(B')\ne B'$, then $C_{\bar P}(B')/B'$ is a nontrivial normal subgroup of the $p$-group $\bar P/B'$, so it meets the center of $\bar P/B'$ nontrivially, and the preimage of an order-$p$ subgroup of this intersection is abelian and normal and strictly contains $B'$. Thus $B'$ is not scalar, and its weight spaces number at least two and are permuted transitively by irreducibility. The stabilizer of one of them is proper. By induction its representation there has a monomial basis, which we transport to the other weight spaces by coset representatives. The kernel of the action on the lines of the resulting basis consists of diagonal matrices.
\end{proof}

\begin{lemma}\label{lem:local-formula}
In the setting above let $F$ be the completion at the point, $F_1=F^{C'}$, and let $B\triangleleft P$ be abelian of index $e$. The group $P$ maps isomorphically to its image in $\Gal(F_1/F_1^P)$. Write $D'_P$, $D_{P/B}$ and $D_B$ for the normalized differents of $F_1/F_1^P$, $F_1^B/F_1^P$ and $F_1/F_1^B$, let $b_B$ be the last upper ramification jump of $F_1/F_1^B$, with $b_B=0$ for $B=1$, and let $B^j$ be its upper ramification groups in the usual left-continuous numbering. Then
\[
 D_I=1-\frac1{|I|}+\frac{D'_P-1+1/|P|}{\mu},\qquad D'_P=D_{P/B}+\frac{D_B}{e},\qquad D_B=1-\frac1{|B|}+\sum_{j=1}^{b_B}\Bigl(1-\frac1{|B^j|}\Bigr),
\]
and consequently
\begin{equation}\label{eq:local}
 D_I=1-\frac1{|I|}+\frac{e\,D_{P/B}-e+1+b_B}{e\mu}-\sum_{j=1}^{b_B}\frac1{e\mu|B^j|}.
\end{equation}
\end{lemma}

\begin{proof}
In a totally ramified separable tower the normalized different is that of the bottom plus that of the top divided by the bottom degree \cite[Ch.~III, Proposition~8]{Serre}. The extensions $F/F_1$ and $F_1^P/F^I$ are tame of degrees $|C'|$ and $\mu$, with normalized differents $1-1/|C'|$ and $1-1/\mu$. Hence
\[
 D_I=1-\frac1\mu+\frac{D'_P}{\mu}+\frac{1-1/|C'|}{\mu|P|}=1-\frac1{|I|}+\frac{D'_P-1+1/|P|}{\mu},
\]
and the tower $F_1\supset F_1^B\supset F_1^P$ gives $D'_P=D_{P/B}+D_B/e$. The field $F_1^B$ is a Laurent series field over $k$, and $F_1/F_1^B$ is totally ramified abelian with group $B$, so its upper jumps are integers by the Hasse--Arf theorem \cite[Ch.~V, \S7, Theorem~1]{Serre}. Then $B^{\upsilon+}=\bigcup_{\upsilon'>\upsilon}B^{\upsilon'}$ satisfies $|B^{\upsilon+}|=|B^j|$ for $j-1\le\upsilon<j$, and the integral formula \cite[Lemma~2.3]{companion-taylor} gives the formula for $D_B$. Substituting, the terms $1/|P|=1/(e|B|)$ cancel and \eqref{eq:local} follows.
\end{proof}

\begin{lemma}\label{lem:tame}
For a faithful finite tame action on a smooth projective connected curve of genus at least two, the normalized genus is at least $1/42$, and at least $1/6$ for a cyclic group.
\end{lemma}

\begin{proof}
By \eqref{eq:RH} the normalized genus is $2g_0-2+\sum_i(1-1/e_i)$, where $g_0$ is the genus of the quotient and $e_i\ge2$ are the branch indices. For $g_0\ge1$ a positive value is at least $1/2$. On a rational quotient at least three branch values are needed, five give at least $1/2$, and four give at least $1/6$ unless all indices are two, which gives zero. For a triple of ordered indices $e_1\le e_2\le e_3$, the cases $e_1\ge4$ and $e_1=3$, $e_2\ge4$ give at least $1/6$, and $(3,3,e_3)$ requires $e_3\ge4$ and gives at least $1/12$. For $e_1=2$ positivity requires $e_2\ge3$. Then $e_2\ge6$ gives at least $1/6$, while $e_2=3,4,5$ require $e_3\ge7,5,5$ and give at least $1/42,1/20,1/10$, respectively. For a cyclic group each index divides the least common multiple of the other two: otherwise the quotient by the inertia groups at the other two branch values leaves at most one tame branch value on a rational base, which is impossible for a nontrivial cover by \eqref{eq:RH}. This excludes $(3,3,e_3)$, and $(2,3,e_3)$, $(2,4,e_3)$ in the ranges above, and forces $e_3=10$ for $(2,5,e_3)$, which gives $1/5$.
\end{proof}

\subsection{Graphs, stabilizers and low genus}\label{subsec:inputs}
We recall three results of \cite{companion-decision} about a finite group acting on a curve and on a graph. A $\gamma$-semilinear automorphism of a curve, for $\gamma\in\Aut(k/K)$, is given on geometric points by coefficient conjugation by $\gamma$ followed by a $k$-isomorphism from the conjugate curve back to the curve. Let $\mathcal L(d)$ be the largest order of an element of the symmetric group on $d$ letters, that is, the largest least common multiple of the parts of a partition of $d$.

\begin{theorem}[{\cite[Theorem~3.1]{companion-decision}}]\label{thm:threshold}
Let $\Fpr$ be the prime field of characteristic $\chi$, let $[K:\Fpr(\mathbf t)]\le a$ for a finite transcendence basis $\mathbf t$ and an integer $a\ge1$, and put $k=\overline K$. Let a finite group $J$ act faithfully by $k$-automorphisms on a smooth connected projective $k$-curve $W$ of genus at most one, and faithfully and transitively on a finite connected simple graph $\Gamma$ of maximum degree at most $d\ge2$, with a marked vertex $v$. Suppose that for every $\gamma\in\Aut(k/K)$ there are a $\gamma$-semilinear automorphism $w_\gamma$ of $W$ and a graph automorphism $w'_\gamma$ fixing $v$, both normalizing $J$, with $w_\gamma\tau w_\gamma^{-1}=w'_\gamma\tau w'^{-1}_\gamma$ for $\tau\in J$ under the two identifications. Then $|J|\le T_\chi(a,d)$, where the integer $T_\chi(a,d)$ is defined as follows. Put $\omega=6$ for $\chi=0$ and $\omega=24$ otherwise, and for positive integers $r,u,h$ (also $r=0$ in $M_d$)
\[
\begin{aligned}
 M_d(r)&=1+d\sum_{i=0}^{r-1}(d-1)^i,& \Lambda_r&=a\omega d^{r-1}M_d(2r-1),\\
 Z_0(u)&=2(au)^2,&Z_p(u)&=p^{au}-1,\\
 E_0(u)&=\lcm\{1,\dots,129(5^u-1)(3u)^6\},& E_p(u)&=\max\Bigl\{4p^u,\,48u^3\Bigl\lceil\sqrt{48(p^2+1)/(p-1)}\Bigr\rceil\Bigr\},\\
 B_0&=6E_0(\Lambda_6)^2,& B_p&=24d^{23}E_p(\Lambda_{24})^{24d},\\
 Y_0(h)&=Z_0\bigl(2d!\,h^{d+\lfloor\log h\rfloor}\bigr),&Y_p(h)&=Z_p\bigl(2\mathcal L(d)h^{1+\lfloor\log h\rfloor}\bigr),\\
 F_d&=ad\mathcal L(d),& h_*&=\max\{8^3,(2d)^3\},
\end{aligned}
\]
and
\[
 T_\chi(a,d)=\max\bigl\{60,\ B_\chi,\ 2\chi,\ 2Y_\chi(2),\ (p^{F_d}-1)d^{2(F_d-1)}p^{dF_d},\ (2Y_p(h_*)+1)^3\bigr\},
\]
omitting the last two entries in characteristic zero.
\end{theorem}

In this theorem $E_\chi(u)$ bounds the order of a torsion point on an elliptic curve over a field of total degree at most $u$ over $\Fpr(\mathbf t)$, given in characteristic $p$ by a constant model or with transcendental $j$-invariant \cite[Lemma~3.3]{companion-decision}, and $Z_\chi(u)$ bounds the order of a root of unity with at most $u$ conjugates over $K$ \cite[Lemma~3.2]{companion-decision}. All these functions are monotone in their arguments.

\begin{theorem}[{\cite[Theorem~4.1]{companion-decision}}]\label{thm:stabilizer}
Let $J$ act faithfully and transitively on a finite connected simple graph $\Gamma$ of maximum valency at most $d\ge2$, and suppose that $1\ne A=S^\kappa\triangleleft J$ for a finite simple group $S$ and $\kappa\ge1$, with $t_0\le T$ orbits on vertices, where $T\ge1$. Fix a vertex $v$ and put $H=J_v$, $h=|H|$. With $z=\lceil\log d\rceil$ set
\[
 \mathcal B(M)=d^{T-1}M^{2dTz},\qquad
 \mathcal D(M)=d^{T(1+d)}\mathcal B(M)^{dT}=d^{T(1+dT)}M^{2d^2T^2z}.
\]
Then $|A_v|\le\mathcal B(M)$ and $h\le\mathcal D(M)$, where one may take $M=1$ if $A$ is abelian and $M=|S|$ otherwise. If $S$ is nonabelian and embeds in $\PGL_{l'}$ over some field for some $l'\le l$, one may take
\[
 M=M_l=\max\bigl\{b_d,\ l!,\ \bigl((l^3b_d)^{\lceil\log l\rceil}d^{2T(2l-2)}\bigr)^{2l-1}\bigr\},
\]
where $b_d\ge\max(60,d)$ is the cutoff of \cite[\S4.2]{companion-decision}, which bounds the orders of all nonabelian finite simple groups whose prime divisors are at most $d$.
\end{theorem}

The number of vertices is both $|J|/h$ and $t_0|A|/|A_v|$, hence
\[
 [J:A]=\frac{t_0h}{|A_v|}\le T\mathcal D(M),\qquad
 1+\lfloor\log h\rfloor\le1+\bigl\lfloor T(1+dT)\log d+2d^2T^2z\log M\bigr\rfloor.
\]
For fixed $d,T,l$ these bounds on $[J:A]$ and $h$ are independent of the multiplicity $\kappa$, the characteristic and the field size, and $\log M_l$ grows at most quadratically in $l$. The order of $J$ also involves the factor $|A|=|S|^\kappa$.

\begin{theorem}[{\cite[Theorem~5.1]{companion-decision}}]\label{thm:large-factors}
Let $J$ act faithfully and transitively on a finite connected simple graph with $m$ vertices and valency at most $d\ge2$, with $H=J_v$ and $h=|H|$. Suppose that $A=S^\kappa\triangleleft J$ with $S$ nonabelian simple and $\kappa\ge1$, and that $A$ has $t_0\le T$ orbits. Let $n_1\ge m$. For the assertions on the genus, let $J$ also act faithfully on a smooth projective connected curve $W$ over an algebraically closed field, whose characteristic need not be that of $S$. Put
\[
 \vartheta=d^{2T},\qquad c=3dT\lceil\log(\vartheta\,\vartheta!)\rceil+27d,\qquad
 \Psi(\upsilon)=T(1+d)z+dT\bigl((T-1)z+2dTz\upsilon\bigr),
\]
and for any padding $\beta\ge1$ put $c_1=c+\lceil\log\beta\rceil$, $c_2=\Psi(c_1)$ and $c_3=\Psi(4z+\lceil\log\beta\rceil)$. Then $g(W)\ge2$ in each of the following cases, and the bounds on $h$ and $n_1$ use only the action on the graph.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $S$ is classical of type $A_r$, ${}^2A_r$, $B_r$, $C_r$, $D_r$ or ${}^2D_r$, of absolute rank $r\ge12$ over the field parameter $q=s^f$ with $s$ prime, then $h\le q^{c_2r}$ and
\[
 \delta(W,J)^{-1}\le Tq^{(c_2+144)r},\qquad \log_qn_1\ge r^2/32-c_2r.
\]
\item If $S$ is the alternating group of degree $b\ge10$, then $h\le2^{c_3b}$ and
\[
 \delta(W,J)^{-1}\le T2^{(c_3+10)b},\qquad \log n_1\ge(b/2)\log(b/3)-c_3b.
\]
\item If $r\ge r_0\coloneqq512(c_2+144)$ in the first case, or $b\ge b_0\coloneqq3\cdot2^{18(c_3+10)}$ in the second, then $h\le n_1$ and $\delta(W,J)^{-1}\le Tn_1^{1/8}$.
\end{enumerate}
\end{theorem}

\subsection{A comparison at large rank}\label{subsec:comparison}
The following consequence of Theorem~\ref{thm:large-factors} uses a weaker comparison than the one in \cite{companion-decision}.

\begin{proposition}\label{prop:comparison}
In Theorem~\ref{thm:large-factors}, assume the curve action and, for some $g,R\ge0$,
\begin{equation}\label{eq:comparison}
 n_1\delta(W,J)\le\mathcal N\ell^2,\qquad \mathcal N=2+2g+R,\qquad \ell=1+\lfloor\log h\rfloor.
\end{equation}
If $r\ge r_0$ or $b\ge b_0$, then $n_1\le(256T\mathcal N)^{4/3}$.
\end{proposition}

\begin{proof}
For $\upsilon\ge0$ the function $(1+\upsilon)^22^{-\upsilon/8}$ attains its maximum at $\upsilon=16/\ln2-1$, and its value there is $256\cdot2^{1/8}/(\exp(2)(\ln2)^2)<256$ since $\exp(1)>5/2$, $\ln2>1/2$ and $2^{1/8}<3/2$. Thus
\begin{equation}\label{eq:log-square}
 (1+\upsilon)^2\le256\cdot2^{\upsilon/8}\qquad(\upsilon\ge0).
\end{equation}
By Theorem~\ref{thm:large-factors}(3), $h\le n_1$, so $\ell^2\le(1+\log n_1)^2\le256n_1^{1/8}$, and \eqref{eq:comparison} gives
\[
 n_1\le\delta(W,J)^{-1}\mathcal N\ell^2\le Tn_1^{1/8}\mathcal N\ell^2\le256T\mathcal Nn_1^{1/4}.\qedhere
\]
\end{proof}

\section{Parabolic subgroups of finite groups of Lie type}\label{sec:lie}

We compute the index of a fixed parabolic subgroup of a finite simple group of Lie type and exhibit a cyclic quotient of it of order prime to the defining characteristic. We write $s$ for the defining prime of the group, which in the application is the characteristic $p$ of the curve, and $\mathcal F$ for a Steinberg endomorphism.

\subsection{Models and exceptional parameters}\label{subsec:lie-models}
We specify the finite groups and the root data used to count flags, including the twisted types.

\begin{lemma}\label{lem:lie-models}
Let $\mathbf G$ be a simple simply connected algebraic group over $\overline{\mathbb F}_s$ with a Steinberg endomorphism $\mathcal F$, and put $G_{\mathcal F}=\mathbf G^{\mathcal F}$ and $Z_{\mathcal F}=Z(G_{\mathcal F})$. Outside the eight groups $G_{\mathcal F}$ in the table below, $G_{\mathcal F}$ is perfect and $S=G_{\mathcal F}/Z_{\mathcal F}$ is nonabelian simple. Every simple group of Lie type is such a quotient or one of the simple derived groups in the table. With $r$ the absolute rank, $Z_{\mathcal F}=Z(\mathbf G)^{\mathcal F}$ and $|Z_{\mathcal F}|\le r+4$.

Let $\mathbf T$ be an $\mathcal F$-stable maximal torus, $\Phi$ the root system and $\Phi^+$ the positive roots for an $\mathcal F$-stable Borel subgroup containing $\mathbf T$. On the real character space $X^*(\mathbf T)\otimes\mathbb R$ write $\mathcal F^*=\lambda\varphi_0$ with $\lambda>0$ and $\varphi_0$ of finite order. Write $q=s^f$ for the conventional parameter, so that unitary groups consist of matrices over $\mathbb F_{q^2}$. The scale $\lambda$ is $q$, except for ${}^2B_2$, ${}^2G_2$ and ${}^2F_4$, in characteristics $2,3,2$ respectively, where $q=s^{2i+1}$ and $\lambda=\sqrt q$, and the simple groups in these three families have $i\ge1$. In particular $\lambda\ge2$ outside the table.

\begin{center}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{@{}lcc@{}}\hline
Excluded $G_{\mathcal F}$ & Order & Structure\\
\hline
$\SL_2(2)$ & $6$ & solvable\\
$\SL_2(3)$ & $24$ & solvable\\
$\SU_3(2)$ & $216$ & solvable\\
$\Sp_4(2)$ & $720$ & derived group $\mathrm A_6$\\
$G_2(2)$ & $12096$ & derived group $\PSU_3(3)$\\
${}^2B_2(2)$ & $20$ & solvable\\
${}^2G_2(3)$ & $1512$ & derived group $\PSL_2(8)$\\
${}^2F_4(2)$ & $35942400$ & derived group ${}^2F_4(2)'$ of index two\\
\hline\end{tabular}\end{center}
\end{lemma}

\begin{proof}
The classification of finite nonabelian simple groups is used in the form of Li and Xia \cite[\S2.2.1 and Remark~2.1]{LX}. For the realization and the exceptions we use Malle and Testerman \cite[Theorem~24.17 and Remark~24.18]{MT} for simple simply connected groups with a Steinberg endomorphism. Equivalently, \cite{LX} identifies the fourth, fifth and seventh groups with $\mathrm S_6$, $\PSU_3(3){:}2$ and $\mathrm P\Gamma\mathrm L_2(8)$, whose indicated simple normal subgroups are perfect with cyclic quotients of orders $2,2,3$. A group that is solvable modulo a central subgroup is solvable, so the solvable entries contribute no simple nonabelian factor. For the classical types one may take $A_r$ for $r\ge1$, ${}^2A_r$ for $r\ge2$, $C_r$ for $r\ge2$, $B_r$ for $r\ge3$ and odd $q$, and $D_r,{}^2D_r$ for $r\ge4$, since $B_2=C_2$ and the even-field $B_r$ model can be replaced by $C_r$ \cite[Remark~24.9 and Table~27.1]{MT}.

By Geck and Malle \cite[Proposition~1.4.18, Examples~1.4.20--21, Theorem~1.6.5 and Table~1.3]{GM}, the scale is as stated: a power $\mathcal F^{f'}$ which is a Frobenius map over a field of size $q'$ gives $\lambda^{f'}=q'$, and $\mathcal F^*=\lambda\varphi_0$ with $\varphi_0$ of finite order. In particular the orders of the last three families, in the conventional parameter, are
\[
 q^2(q-1)(q^2+1),\qquad q^3(q-1)(q^3+1),\qquad
 q^{12}(q-1)(q^3+1)(q^4-1)(q^6+1).
\]
Substituting $q=2,3,2$ gives the last three orders in the table. The first five orders are $q(q^2-1)$ twice, $q^3(q^2-1)(q^3+1)$, $q^4(q^2-1)(q^4-1)$ and $q^6(q^2-1)(q^6-1)$.

The equality of centers is \cite[Corollary~24.13]{MT}. For the bound, in the simply connected datum the character group $X^*(\mathbf T)$ of a maximal torus $\mathbf T$ is the weight lattice, and the center of $\mathbf G$ is $\Hom(X^*(\mathbf T)/\mathbb Z\Phi,\overline{\mathbb F}_s^\times)$ \cite[Remark~1.3.5 and Proposition~1.5.2]{GM}. The index of the root lattice is $r+1,2,2,4,3,2,1,1,1$ in types $A,B,C,D,E_6,E_7,E_8,F_4,G_2$ \cite[Table~1.2]{GM}, and taking fixed points does not increase this bound. The fixed center orders are $\gcd(r+1,q\mp1)$ in linear and unitary type, $\gcd(2,q-1)$ in types $B,C,E_7$, $\gcd(4,q^r\mp1)$ in split and twisted type $D$, $\gcd(3,q\mp1)$ in split and twisted type $E_6$, and $1$ otherwise \cite[Table~24.2]{MT}.
\end{proof}

\subsection{Exact flag and cyclic quotient formulas}\label{subsec:lie-flags}
We compute the index of a fixed parabolic and bound the cyclic quotients needed in the genus estimate.

\begin{lemma}\label{lem:parabolic-index}
Use a model of Lemma~\ref{lem:lie-models} outside the table. Fix an $\mathcal F$-stable Borel subgroup and maximal torus $\mathbf B\supset\mathbf T$. Let $\Pi$ be the corresponding simple roots, $\mathcal W$ the absolute Weyl group, and $w\mapsto w^\dagger$ the automorphism of $\mathcal W$ induced by the permutation of simple reflections. For one orbit $O\subset\Pi$ of this permutation put $\mathcal I=\Pi\setminus O$, let $\mathbf P_{\mathcal I}$ be the standard parabolic subgroup and $S_1=\mathbf P_{\mathcal I}^{\mathcal F}/Z_{\mathcal F}$. Let $\Phi_{\mathcal I}\subset\Phi$ be the subsystem spanned by $\mathcal I$, and write $N_+=|\Phi^+|$, $N_{\mathcal I}=|\Phi_{\mathcal I}^+|$, $\varrho=N_+-N_{\mathcal I}$, so that $\dim\mathbf G=2N_++r$, and
\[
 \Sigma_{\mathcal I}(\lambda)=\sum_{w\in\mathcal W_{\mathcal I},\ w^\dagger=w}\lambda^{\len(w)},\qquad \Sigma_\Pi(\lambda)=\sum_{w\in\mathcal W,\ w^\dagger=w}\lambda^{\len(w)},
\]
where $\len$ is the length in the absolute Coxeter system. Then
\begin{equation}\label{eq:parabolic-index}
 [S:S_1]=\frac{\Sigma_\Pi(\lambda)}{\Sigma_{\mathcal I}(\lambda)}\le|\mathcal W|\lambda^\varrho,\qquad
 |S|=\frac{\lambda^{N_+}\det(\lambda\cdot1-\varphi_0^{-1})\Sigma_\Pi(\lambda)}{|Z_{\mathcal F}|}\ge\frac{\lambda^{\dim\mathbf G}}{2^r(r+4)}.
\end{equation}
\end{lemma}

\begin{proof}
The existence of the pair and the induced permutation are \cite[Example~1.4.10 and \S1.6.1]{GM}. The Bruhat decomposition of the fixed group \cite[Theorem~24.1 and Proposition~24.3]{MT} partitions the finite flag set into cells indexed by the $\dagger$-fixed elements of $\mathcal W$, of sizes $\lambda^{\len(w)}$. For a $\dagger$-stable subset $\mathcal I$, the stable standard parabolic has fixed group a parabolic with a fixed Levi decomposition \cite[Proposition~26.1(a)--(b)]{MT}. Since $\mathbf P_{\mathcal I}$ is the union of the Bruhat double cosets of the elements of $\mathcal W_{\mathcal I}$, precisely the fixed cells with these indices occur in $\mathbf P_{\mathcal I}^{\mathcal F}/\mathbf B^{\mathcal F}$. The center lies in $\mathbf T^{\mathcal F}$ and cancels from the index.

In either Weyl group the length is the number of positive roots made negative. A simple reflection permutes the other positive roots and negates its simple root, so multiplying by it changes this count by one, and a nonidentity element sends some simple root to a negative root, since the stabilizer of the base is trivial. Successive decreases give a word realizing the count. The action on bases is simply transitive \cite[\S1.2.6]{GM}, so the element carrying the base to its negative is the unique longest element. Reflections in $\mathcal I$ leave the coefficients outside $\mathcal I$ unchanged, so the length in $\mathcal W_{\mathcal I}$ is the same count. Both longest elements are $\dagger$-fixed, since $\dagger$ preserves the generating sets. Thus $\lambda^{N_{\mathcal I}}\le\Sigma_{\mathcal I}(\lambda)$ and $\lambda^{N_+}\le\Sigma_\Pi(\lambda)\le|\mathcal W|\lambda^{N_+}$.

The formula for $|S|$ is \cite[\S1.6.4 and Theorem~1.6.5]{GM} for $\mathbf G$, divided by $|Z_{\mathcal F}|$, and the determinant is $|\mathbf T^{\mathcal F}|$. Its eigenvalue factors have absolute values between $\lambda-1$ and $\lambda+1$ since $\varphi_0$ has finite order. Hence $|S|\ge\lambda^{2N_+}(\lambda-1)^r/(r+4)$, which gives \eqref{eq:parabolic-index} since $\lambda\ge2$.
\end{proof}

\begin{lemma}\label{lem:cyclic-quotient}
In Lemma~\ref{lem:parabolic-index} let $\mathbf L_{\mathcal I}$ be the standard Levi subgroup and $\psi$ the map from the parabolic to $\mathbf U=\mathbf L_{\mathcal I}/[\mathbf L_{\mathcal I},\mathbf L_{\mathcal I}]$. There is a surjection
\begin{equation}\label{eq:cyclic-quotient}
 S_1\longrightarrow\mathbf U^{\mathcal F}/\psi(Z_{\mathcal F})\simeq\mathbb Z/\bigl((\lambda^{|O|}-1)/|\psi(Z_{\mathcal F})|\bigr),\qquad
 \frac{\lambda^{|O|}-1}{|\psi(Z_{\mathcal F})|}\ge\frac{\lambda^{|O|}-1}{r+4}.
\end{equation}
In particular this quotient has order prime to $s$.
\end{lemma}

\begin{proof}
The simple coroots form a basis of the cocharacter group $X_*(\mathbf T)$ by simple connectedness \cite[Example~1.2.16 and \S1.5.1]{GM}. Let $\varpi_i$ be the dual basis. The standard Levi subgroup has maximal torus $\mathbf T$ and roots $\Phi_{\mathcal I}$. For a connected reductive group the derived group is connected semisimple and generated by root groups, and together with the connected center it generates the group \cite[\S1.1.12 and Remark~1.3.6]{GM}. For $\mathbf L_{\mathcal I}$ the connected center has dimension $r-|\mathcal I|$ by the description of the center as a common kernel \cite[Remark~1.3.5]{GM}, since $\Phi_{\mathcal I}$ has rank $|\mathcal I|$. The derived group therefore has rank $|\mathcal I|$: it meets the connected center in a finite group, and a maximal torus of the derived group times that center is a maximal torus of the product, because its centralizer is that torus times the center \cite[Theorem~1.3.2]{GM}. The coroot tori for $i\in\mathcal I$ lie in the derived group by the rank-one maps from $\SL_2$ \cite[\S1.3.1]{GM}, using opposite root groups of the Levi subgroup, and they generate a torus $\mathbf T_{\mathcal I}$ of dimension $|\mathcal I|$. It is maximal in the derived group, so $\mathbf T\cap[\mathbf L_{\mathcal I},\mathbf L_{\mathcal I}]=\mathbf T_{\mathcal I}$ by the same centralizer theorem. On geometric points $\mathbf U=\mathbf T/\mathbf T_{\mathcal I}$, surjectivity coming from the connected center. Since the cocharacters of $\mathbf T_{\mathcal I}$ form the direct summand spanned by the other simple coroots, the coordinates of this quotient are the $\varpi_i$ with $i\in O$.

Write $i\mapsto i^\dagger$ for the permutation of the base \cite[\S1.6.1]{GM}. The isogeny rule \cite[Definition~1.2.9(I2) and \S1.3.11]{GM} is $\mathcal F_*\alpha_i^\vee=q_i\alpha_{i^\dagger}^\vee$ with each $q_i$ a power of $s$, possibly $1$. Pairing with the simple coroots gives $\mathcal F^*\varpi_{i^\dagger}=q_i\varpi_i$. On an orbit of size $|O|$, the $|O|$-th power of $\lambda^{-1}\mathcal F^*$ multiplies each basis vector by the positive real number $\prod_{i\in O}q_i/\lambda^{|O|}$, and finite order forces this to be $1$. In coordinates the fixed-point equations are $y_{i^\dagger}=y_i^{q_i}$, so one coordinate determines all, and the last equation is $y_i^{\lambda^{|O|}-1}=1$. This gives a cyclic group of order $\lambda^{|O|}-1$, since $\lambda^{|O|}$ is a power of $s$ greater than one. For the Suzuki and Ree groups the product is $q$, not $q^2$.

The kernel of $\psi$ is the connected group $R_u(\mathbf P_{\mathcal I})\rtimes[\mathbf L_{\mathcal I},\mathbf L_{\mathcal I}]$, which is $\mathcal F$-stable with finite fixed group. If $\tau_1$ lifts a fixed element of $\mathbf U$, then $\tau_1^{-1}\mathcal F(\tau_1)$ lies in this kernel, and by the Lang--Steinberg theorem \cite[Theorem~1.4.8]{GM} it equals $\tau_2^{-1}\mathcal F(\tau_2)$ with $\tau_2$ in the kernel. Then $\tau_1\tau_2^{-1}$ is a fixed lift. Dividing by $Z_{\mathcal F}$ therefore divides the order exactly by $|\psi(Z_{\mathcal F})|\le r+4$ (Lemma~\ref{lem:lie-models}).

The loss $|\psi(Z_{\mathcal F})|$ can be computed by integer lattice operations. Put $\Xi=X^*(\mathbf T)/(\mathbb Z\Phi+(\mathcal F^*-1)X^*(\mathbf T))$. Then $Z_{\mathcal F}=\Hom(\Xi,\overline{\mathbb F}_s^\times)$ by the root-kernel and fixed-point conditions, and for any $i\in O$, $|\psi(Z_{\mathcal F})|$ is the prime-to-$s$ part of the order of the image of $\varpi_i$ in $\Xi$. Indeed one coordinate determines the fixed tuple, and on decomposing $\Xi$ into cyclic summands the values of these homomorphisms on a given element generate the roots of unity of order the least common multiple of the prime-to-$s$ parts of its component orders.
\end{proof}

\subsection{Deletions and exponents}\label{subsec:lie-deletions}
We choose the deleted nodes so as to control the ratio $\varrho/\dim\mathbf G$.

\begin{lemma}\label{lem:deletions}
The following choices of $O$ in Lemmas~\ref{lem:parabolic-index}--\ref{lem:cyclic-quotient} give the displayed values, with the conventions $A_0=\varnothing$, $B_1=C_1=A_1$ and $D_3=A_3$ for the remaining diagrams.

\begin{center}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{@{}lcccccc@{}}\hline
Type & Remaining diagram & $|O|$ & $N_+$ & $N_{\mathcal I}$ & $\dim\mathbf G$ & $\varrho$\\
\hline
$A_r$ & $A_{r-1}$ & 1 & $r(r+1)/2$ & $r(r-1)/2$ & $r(r+2)$ & $r$\\
${}^2A_r$ & $A_{r-2}$ & 2 & $r(r+1)/2$ & $(r-2)(r-1)/2$ & $r(r+2)$ & $2r-1$\\
$B_r,C_r$ & $B_{r-1},C_{r-1}$ & 1 & $r^2$ & $(r-1)^2$ & $r(2r+1)$ & $2r-1$\\
$D_r,{}^2D_r$ & $D_{r-1}$ & 1 & $r(r-1)$ & $(r-1)(r-2)$ & $r(2r-1)$ & $2r-2$\\
${}^3D_4$ & $3A_1$ & 1 & 12 & 3 & 28 & 9\\
$G_2$ & $A_1$ & 1 & 6 & 1 & 14 & 5\\
$F_4$ & $B_3$ & 1 & 24 & 9 & 52 & 15\\
$E_6$ & $D_5$ & 1 & 36 & 20 & 78 & 16\\
${}^2E_6$ & $A_5$ & 1 & 36 & 15 & 78 & 21\\
$E_7$ & $E_6$ & 1 & 63 & 36 & 133 & 27\\
$E_8$ & $E_7$ & 1 & 120 & 63 & 248 & 57\\
${}^2B_2$ & $\varnothing$ & 2 & 4 & 0 & 10 & 4\\
${}^2G_2$ & $\varnothing$ & 2 & 6 & 0 & 14 & 6\\
${}^2F_4$ & $B_2$ & 2 & 24 & 4 & 52 & 20\\
\hline\end{tabular}\end{center}
\end{lemma}

\begin{proof}
We use the diagrams of \cite[Table~1.1]{GM} and the permutations of the base in \cite[\S\S1.2.18--19, 1.4.20--21 and 1.6.1, and Table~1.3]{GM}. Delete one end in split type $A$, both exchanged ends in ${}^2A$, and the end away from the double edge in types $B$ and $C$, either node in rank two. In type $D$ delete the tip away from the fork, which is fixed by the involution. In rank four choose an outer tip fixed by the chosen involution, or any outer tip in the split case. Triality cycles the three tips, and we delete the center. Delete either node in $G_2$, and the short-root end of $F_4$, leaving two long nodes and one short node. In the $E$ diagrams the arms from the branch node have lengths $(1,2,j-4)$ for $E_j$. In split type shorten the longest arm by one, either arm of length two for $E_6$. In ${}^2E_6$ the two arms of length two are exchanged, so we delete the fixed arm of length one. In ${}^2B_2$ and ${}^2G_2$ delete both nodes, and in ${}^2F_4$ the two exchanged ends. Each deletion is one orbit, including the adjacent pair for ${}^2A_2$, and $\lambda^{|O|}=q$ in the last three rows.

For the classical counts, $A_r$ has one positive root $e_i-e_j$ for each pair among $r+1$ coordinates, $D_r$ has the two roots $e_i\pm e_j$ for each $i<j$, and $B_r,C_r$ add one positive axial root for each coordinate. The exceptional counts are $6,24,36,63,120$ positive roots for $G_2,F_4,E_6,E_7,E_8$ (Bourbaki \cite[Chap.~VI, Planches~V--IX]{Bou}). Alternatively all counts follow from \cite[Table~1.3]{GM}, since the lowest power of $\lambda$ in the order polynomial is $\lambda^{N_+}$ by \cite[Theorem~1.6.5]{GM}, the determinant having nonzero constant term and the flag sum having constant term one. Counts add over components, and subtracting $N_{\mathcal I}$ and forming $2N_++r$ give the last two columns. As a check on conventions, for ${}^2A_2$, ${}^2B_2$ and ${}^2G_2$ the $\dagger$-fixed dihedral Weyl elements are only the identity and the longest element, since the two alternating reduced words of each intermediate length are exchanged, and this gives the indices $1+q^3,1+q^2,1+q^3$. The triality denominator is $1+q^3$ by cycling the three commuting reflections, and the ${}^2F_4$ denominator is $1+\lambda^4=1+q^2$ by the same dihedral calculation.
\end{proof}

\begin{corollary}\label{cor:exponents}
The maximum of $\varrho/\dim\mathbf G$ outside the last three rows is $3/8$, attained at ${}^2A_2$. With $s=p$ the bounds $\varrho/\dim\mathbf G\le\theta$ and the corresponding $\nu=(1-\theta)^{-1}$ are
\[
\begin{array}{c|ccc}
p&3&2&\ge5\\ \hline
\theta&3/7&2/5&3/8\\
\nu&7/4&5/3&8/5.
\end{array}
\]
\end{corollary}

\begin{proof}
The ratio for $A_r$ is $1/(r+2)$. For ${}^2A_r$, $3\dim\mathbf G-8\varrho=(3r-4)(r-2)\ge0$. For $B_r,C_r$ it is $6r^2-13r+8$, positive at $r=2$ and increasing, and for $D_r,{}^2D_r$ it is $6r^2-19r+16$, positive and increasing for $r\ge4$. The next seven rows give the ratios $9/28,5/14,15/52,8/39,7/26,27/133,57/248$, all smaller than $3/8$. The parameter $q=3$ is allowed for ${}^2A_2$. The last three rows give $2/5,3/7,5/13$ in characteristics $2,3,2$, and $5/13<2/5$.
\end{proof}

\section{Class maps and crossings}\label{sec:crossings}

We state the uniform estimates in positive characteristic and construct the objects used in their proof: the class map, the graph of the generic class, the crossings and the comparison of genera along paths.

\subsection{Class sizes and normalized genera}\label{subsec:setting}
Let $\chi$ be $0$ or a prime $p$, let $a\ge1$ and $d\ge2$ be integers, let $K$ have total degree at most $a$ over $\Fpr(\mathbf t)$ for a finite transcendence basis $\mathbf t$, and put $k=\overline K$. Let $X/k$ be a smooth projective connected curve of genus $g$. Take a finite set of distinct integral curves in $X\times X$ other than the diagonal, stable under transposition, such that both projections from the normalization of each are finite and separable. We call the normalized curves, with their two projections to $X$, the \emph{moves}. Assume that $X$ and the set of images descend to $K^\perf$, and that the sum of the degrees of the first projections is at most $d$. There are no extra pairs: no pairs of points are identified other than by the moves, so that in the terminology of \cite{companion-decision} the curve $X$ with its moves is a pure diagram on one curve. Let $R$ be the sum of the degrees of the differents of both projections of all the moves, and put $\mathcal N=2+2g+R$.

Classes are the connected components of the graph on the points of $X$ over algebraically closed extensions of $k$ in which the two images of each point of a move are joined. Suppose that the class of a geometric generic point is finite, of size $n$. By \cite[Lemma~2.3]{companion-decision} the classes then have a common finite size bound. By \cite[Lemma~2.6]{companion-decision} there is a separable map $X\to Q$ of degree $n$ whose geometric fibres are the classes. Let $Y$ be the smooth projective curve with function field the Galois closure of $k(X)/k(Q)$, and let $G$ be its Galois group. The \emph{original graph} has as vertices the $k(Q)$-embeddings of $k(X)$ into $k(Y)$, two of them being adjacent when the pair lies on a move. We mark the inclusion $x$. For $\gamma\in\Aut(k/K)$ a \emph{marked lift} of $\gamma$ consists of a $\gamma$-semilinear automorphism of $Y$ normalizing $G$ and a graph automorphism fixing $x$ that induce the same conjugation on $G$. Marked lifts exist for every $\gamma$ (Lemma~\ref{lem:class-map}).

A \emph{normal orbit graph} has as vertices the orbits of a normal subgroup of $G$, with the induced adjacency, loops and repeated edges being discarded. A \emph{starting graph} is a normal orbit graph whose partition is invariant under the graph parts of all marked lifts. For a starting graph let $L_*$ be the full kernel of $G$ on its vertices, and put $J_*=G/L_*$ and $W_*=Y/L_*$. The original graph is a starting graph with $L_*=1$.

Let $T=T_\chi(a,d)$ be the integer of Theorem~\ref{thm:threshold}. For a starting graph with more than $T$ vertices let $\widetilde J_*$ be the permutation group generated by $J_*$ and the graph parts of the marked lifts, which normalize $J_*$. Choose a chief series of $\widetilde J_*$ through $J_*$, so that in the part descending from $J_*$ to $1$ each term is maximal among the proper subgroups of its predecessor that are normal in $\widetilde J_*$. At the first term with more than $T$ orbits, pass to the faithful action on the graph of these orbits. We call this passage a \emph{crossing}. Let $L$ be the full kernel of $G$ on the new vertices, and put $J=G/L$ and $W=Y/L$. Write $m$ for the number of vertices of the crossing, $v$ for the vertex containing $x$, $H=J_v$, $h=|H|$, $\ell=1+\lfloor\log h\rfloor$ and $t_0$ for the number of orbits of the image $A$ of the preceding term. Then $A=S^\kappa$ for a finite simple group $S$ (Lemma~\ref{lem:crossing}). Put
\[
 \Delta\coloneqq\delta(W,J),\qquad \Delta_A\coloneqq\delta(W,A)=[J:A]\Delta.
\]
The crossing has \emph{rank bounded by} $r_*$ if $S$ is cyclic of prime order, sporadic, alternating of degree at most $r_*$, or of Lie type of absolute rank at most $r_*$.

\begin{theorem}\label{thm:uniform}
Suppose that $\chi=p>0$ and that a starting graph has more than $T$ vertices. At every crossing of rank bounded by $r_*$,
\[
 \delta(W_*,J_*)\ge\delta(W,J)\ge c(p,a,d,r_*)>0,\qquad n\le C(p,a,d,r_*)\mathcal N,\qquad \mathcal N\le(2+4d^2)(1+g).
\]
Thus one such crossing suffices for a linear bound on the original class size, whatever the multiplicity $\kappa$ and the size of the defining field of $S$.

Without a restriction on the rank, for every $\varepsilon>0$,
\[
 n\le C(p,a,d,\varepsilon)\mathcal N^{1+\varepsilon},\qquad
 0<\delta(W_*,J_*)^{-1}\le\delta(W,J)^{-1}\le C(p,a,d,\varepsilon)\mathcal N^\varepsilon
\]
for every starting graph with more than $T$ vertices and every crossing of that graph. For $n\le T$ the size bound follows from $n\le T\mathcal N$. Every class has at most $n$ points.
\end{theorem}

The estimates for low genera, for vertex stabilizers and for the simple groups of large rank or degree are effective. At bounded rank in defining characteristic we use a descending chain condition, which gives a least positive value without computing it, so the constants in Theorem~\ref{thm:uniform} are not effective.

\subsection{The original graph and its quotients}\label{subsec:class-map}
We construct the separable quotient whose fibres are the classes, and compare paths in the original graph with paths in invariant quotients. The results of this subsection hold in every characteristic $\chi$.

\begin{lemma}\label{lem:class-map}
The geometric generic class, with the original graph, is a faithful transitive $G$-graph with $n$ vertices and valency at most $d$. Its directed edge orbits correspond to the moves, the orbit of an edge $(y,y')$ to the move with function field $k(Y)^{G_y\cap G_{y'}}$. For every $\gamma\in\Aut(k/K)$ there are a $\gamma$-semilinear automorphism of $Y$ and a graph automorphism fixing $x$ that normalize $G$ and induce the same conjugation, and the restriction of the former to the marked field is the coefficient action of $\gamma$. All geometric classes are the fibres of the separable map $X\to Q$ of degree $n$.
\end{lemma}

\begin{proof}
The curve $X$ with its moves is a pure diagram on one curve, and it is finite by \cite[Lemma~2.3]{companion-decision} since its geometric generic class is finite. By \cite[Lemma~2.6]{companion-decision} there are a smooth projective curve $Q$ and a separable map $X\to Q$ of degree $n$ whose fibres over every algebraically closed extension are exactly the classes, and a finite flat map of degree $n$ has at most $n$ points in each fibre. By \cite[Lemma~2.7]{companion-decision}, $k(Q)$ is the field of rational functions on $X$ with equal pullbacks along every move, the generic class is the set of $k(Q)$-embeddings of $k(X)$ into $k(Y)$, and the moves make it a connected simple graph of valency at most $d$ on which $G$ acts faithfully and transitively.

For an ordered edge $(y,y')$, the generic first fibre of the corresponding move is the set of embeddings of the move field over the source, a single orbit under the absolute Galois group of the source. Since the moves are normalized, the two vertex fields generate the move field, so the fixed field of $G_y\cap G_{y'}$ is the compositum $y(k(X))\,y'(k(X))$ and the closure of a generic pair recovers the move. Distinct integral images share no generic pair. Hence the directed edge orbits correspond to the moves.

Let $\gamma\in\Aut(k/K)$, and let $\gamma_X$ be its coefficient action on $k(X)$, defined by the model of $X$ over $K^\perf$. Extend $\gamma_X$ to an automorphism $s_\gamma$ of an algebraic closure of $k(Y)$, and put $p_\gamma(y)=s_\gamma\circ y\circ\gamma_X^{-1}$ for a vertex $y$. Since $\gamma$ fixes $K^\perf$ and permutes the move images, $\gamma_X$ preserves the equalizer field $k(Q)$, so $p_\gamma(y)$ is again a $k(Q)$-embedding of $k(X)$ into the normal closure $k(Y)$. Applying $\gamma$ to the move equations shows that $p_\gamma$ preserves adjacency, and $p_\gamma(x)=x$. Hence $s_\gamma$ permutes the vertex fields and preserves their compositum $k(Y)$, and $p_\gamma(\tau y)=(s_\gamma\tau s_\gamma^{-1})\,p_\gamma(y)$ for $\tau\in G$. The restriction of $s_\gamma$ to $k(Y)$, acting on $Y$ by inverse pullback, is a $\gamma$-semilinear automorphism, and together with the graph automorphism $p_\gamma$ it normalizes $G$ and induces the same conjugation. On the marked field $s_\gamma$ restricts to $\gamma_X$.
\end{proof}

\begin{lemma}\label{lem:crossing}
For a starting graph with more than $T$ vertices, its crossing is again a starting graph. In the notation above,
\[
 T<m\le n,\quad 1\le t_0\le T,\quad [J:A]=\frac{t_0h}{|A\cap H|}\le Th,
 \quad |S|^\kappa\le mh,\quad 0<\delta(W,J)\le\delta(W_*,J_*).
\]
Moreover $A$ is a minimal nontrivial normal subgroup under the combined geometric and marked action.
\end{lemma}

\begin{proof}
The marked lifts preserve the starting partition and normalize $G$ by Lemma~\ref{lem:class-map}, so they normalize $L_*$, and their graph parts generate with $J_*$ the finite permutation group $\widetilde J_*$. Let $J'\supset J''$ be the consecutive terms of the chain at the crossing, so that $J''$ is the first term with more than $T$ orbits. Each vertex of the starting graph is an orbit of $L_*$, so the orbits of the preimage of $J''$ in $G$ on the original graph are the unions of starting vertices forming one $J''$-orbit. This partition consists of the orbits of a normal subgroup of $G$, and it is invariant under the marked lifts because $J''$ is normal in $\widetilde J_*$. Thus the crossing is a starting graph, with $T<m\le n$. By \cite[Lemma~2.9]{companion-decision}, $J=G/L$ acts faithfully and transitively on the crossing, which is a connected simple graph of valency at most $d$, and faithfully on $W$, the marked lifts descend, and $\delta(W,J)\le\delta(W_*,J_*)$. As $|J|\ge m>T$, Theorem~\ref{thm:threshold} excludes $g(W)\le1$, so $\delta(W,J)>0$.

The group $J'\cap(L/L_*)$ is normal in $\widetilde J_*$ and contains $J''$, whose orbits are the new vertices. It is not $J'$, since the orbit counts of $J'$ and $J''$ differ, so it equals $J''$ by maximality. Thus $A\cong J'/J''$ is a chief factor of $\widetilde J_*$, which proves the minimality, and $A$ is characteristically simple. In the abelian case $A$ is elementary abelian, since its subgroup of elements of a fixed prime order is characteristic. Otherwise the images of a minimal normal subgroup under the automorphisms of $A$ generate $A$, two distinct images commute because they intersect trivially, and the product is direct because each image meets the product of the others in its center, which is trivial. Each factor is simple, being a direct factor, so $A=S^\kappa$ for a finite simple group $S$.

The $A$-orbits on the new vertices correspond to the $J'$-orbits on the starting vertices, so $t_0\le T$, since $J'$ precedes the first term with more than $T$ orbits. By normality all $A$-orbits have size $|A|/|A\cap H|$, so $m=t_0|A|/|A\cap H|$, and $|J|=mh$. This gives $[J:A]=t_0h/|A\cap H|\le Th$ and $|S|^\kappa=|A|\le mh$.
\end{proof}

\begin{lemma}\label{lem:path-comparison}
For a normal orbit graph with full kernel $L$, let $J=G/L$, $W=Y/L$, let $h$ be the order of a vertex stabilizer in $J$ and $\ell=1+\lfloor\log h\rfloor$. Then
\begin{equation}\label{eq:path}
 n\,\delta(W,J)\le2g-2+\tfrac12R\ell(\ell-1).
\end{equation}
\end{lemma}

\begin{proof}
We apply \cite[Lemma~5.8]{companion-decision} to $G$ acting on $Y$ and on the original graph. Here $Y/G_x=X$ has genus $g$. By Lemma~\ref{lem:class-map}, for a directed edge $(y,y')$ the maps from $Y/(G_y\cap G_{y'})$ to $Y/G_y$ and $Y/G_{y'}$ are the two projections of the corresponding move, so $R$ is the sum of their different degrees over the directed edge orbits. That lemma gives \eqref{eq:path}. The inequality involves the original $n$ and $R$, also when the normal orbit graph is a crossing reached from another starting graph.
\end{proof}

\begin{lemma}\label{lem:different-sum}
The different sum satisfies
\[
 R\le4d(g-1+d),\qquad \mathcal N\le(2+4d^2)(1+g).
\]
\end{lemma}

\begin{proof}
Let $\Sigma\subset X\times X$ be a move image whose projections have degrees $i$ and $j$, and let $\widetilde\Sigma$ be its normalization. Let $U_1,U_2$ be the classes of the fibres of the two projections, so that $\Sigma\cdot U_1=i$, $\Sigma\cdot U_2=j$, $U_1^2=U_2^2=0$ and $U_1\cdot U_2=1$. The class $U_1+U_2$ is ample, as the class of an external product of ample line bundles, and $\Sigma-jU_1-iU_2$ is orthogonal to it. By the Hodge index theorem \cite[V, Theorem~1.9]{H}, $(\Sigma-jU_1-iU_2)^2\le0$, that is, $\Sigma^2\le2ij$. The arithmetic genus of a possibly singular curve on the smooth projective surface $X\times X$ satisfies $2p_a(\Sigma)-2=\Sigma\cdot(\Sigma+K_{X\times X})$ \cite[V, Exercise~1.3(a)]{H}, and the canonical class is the sum of the pullbacks of the canonical class of $X$. Hence
\[
 2g(\widetilde\Sigma)-2\le2p_a(\Sigma)-2=\Sigma^2+(2g-2)(i+j)\le2ij+(2g-2)(i+j),
\]
where the first inequality holds because the cokernel of $\mathcal O_\Sigma\to\nu_*\mathcal O_{\widetilde\Sigma}$ for the normalization $\nu$ has finite length. By the Riemann--Hurwitz formula for the two projections, the two different degrees of the move sum to at most $4ij+2(g-1)(i+j)$. By symmetry $d'\coloneqq\sum i=\sum j\le d$, and $\sum ij\le d'^2$. Summing gives $R\le4d'(g-1+d')$, also for the empty set. Increasing $d'$ by one increases $d'(g-1+d')$ by $g+2d'\ge0$, so $R\le4d(g-1+d)$. The second bound follows on expanding, since $d\ge2$.
\end{proof}

\section{Bounded rank}\label{sec:bounded-rank}

We prove the lower bound for the normalized genus at crossings of bounded rank. Throughout this section $\chi=p>0$, and we fix a crossing of rank bounded by $r_*$.

\subsection{A uniform representation and a local reduction}\label{subsec:uniform-rep}
At bounded rank the simple factor has a representation of bounded dimension. The remaining task is to control the local contributions to the genus as the field of the representation varies.

\begin{lemma}\label{lem:bounded-rank-rep}
At a crossing of rank bounded by $r_*$ one has $h\le H_1$ for an effective constant $H_1=H_1(p,a,d,r_*)$. For nonabelian $S$ one also has
\[
 \kappa\le TH_1\mathcal E_1,\qquad \mathcal E_1=H_1!\,d!\,H_1^d.
\]
Except for finitely many simple groups, every nonabelian $S$ that occurs gives a faithful representation $\rho:A\to\GL_l(E)$ over a finite field $E$ of the defining characteristic $s$ of $S$, with $l\le TH_1\mathcal E_1\max(248,2r_*+1)^2$.
\end{lemma}

\begin{proof}
By the classification of finite simple groups in the form of Li and Xia \cite[\S\S2.1--2.2.1 and Remark~2.1]{LX}, a nonabelian simple group is alternating, sporadic, or of Lie type, including the Tits group. At bounded rank only the groups of Lie type of rank at most $r_*$ have unbounded order. Let $S$ be such a group, outside the table of Lemma~\ref{lem:lie-models}, with defining characteristic $s$. We show that $S$ embeds in $\PGL_{l_*}(\overline{\mathbb F}_s)$ with $l_*=\max(248,2r_*+1)$. The classical simple groups are the projective images of the natural modules, of dimension $r+1$ for $A_r$ and ${}^2A_r$, $2r$ for $C_r$, $D_r$ and ${}^2D_r$, and $2r+1$ for $B_r$ in odd characteristic, over the defining field or its quadratic extension, and in the orthogonal cases one takes the derived orthogonal group. For the other types $S=G_{\mathcal F}/Z_{\mathcal F}$, and the central isogeny to the adjoint group has kernel the center on points, so $S$ embeds in the geometric points of the adjoint group \cite[Corollary~24.13, Theorem~24.17 and Proposition~24.21]{MT}. The adjoint representation on the Lie algebra has nontrivial torus weights, the roots. Its kernel on geometric points is a proper normal subgroup, hence finite by simplicity of the connected algebraic group, and central because a connected group acts trivially by conjugation on a finite normal subgroup. As the adjoint group has trivial center, the kernel is trivial. The dimension is the rank plus the number of roots, which is $10,14,28,52,78,133,248$ in types $B_2,G_2,D_4,F_4,E_6,E_7,E_8$, and these ambient groups also cover the twisted families. Projectivization remains faithful on $S$, since the scalars in its preimage are central. Finitely many matrices over $\overline{\mathbb F}_s$ are defined over a finite field.

Apply Theorem~\ref{thm:stabilizer} to the crossing, with normal subgroup $A$ and $t_0\le T$ orbits, taking $M=1$ for abelian $A$, $M=|S|$ for the finitely many groups of bounded order, and $M=M_{l_*}$ for the projective models. The maximum $H_1$ of the resulting bounds $\mathcal D(M)$ is independent of $\kappa$ and of the field.

The conjugations of $J$ induced by the marked lifts form a group of order at most $\mathcal E_1$. Indeed such a conjugation fixes $H$, and it is determined by the permutation it induces on $H$, the permutation of the neighbours of $v$, and the images of one element of $J$ carrying $v$ to each neighbour. Once the two permutations are known, each of these images lies in a known coset of $H$ and has at most $h$ choices. These transporters and $H$ generate $J$, because the orbit of $v$ under the group they generate is closed under taking neighbours, so that group is transitive and contains the stabilizer.

Let $S$ be nonabelian. The direct factors of $A$ are its minimal normal subgroups, since a normal subgroup meeting a factor nontrivially contains it. The combined action permutes them transitively, because the product over an orbit would otherwise contradict the minimality in Lemma~\ref{lem:crossing}. The permutations of the factors induced by $J$ form a group of order at most $[J:A]\le TH_1$, since $A$ fixes each factor, and they are normalized by the permutations induced by the marked lifts, which form a group of order at most $\mathcal E_1$. This proves the bound for $\kappa$. Finally let the factors act by conjugation on the direct sum of their respective endomorphism spaces. Only scalar matrices act trivially on a full matrix algebra, so this representation is faithful, linear, and of dimension at most $\kappa l_*^2$ over a common finite field.
\end{proof}

\begin{lemma}\label{lem:small-range}
One has $\Delta_A=[J:A]\Delta>0$. There is an effective positive lower bound for $\Delta$ when $A$ is abelian or $|S|$ is bounded. In all other cases it suffices to bound $\Delta$ from below when $0<\Delta_A<1/42$, and then $W/A$ is rational with at most four branch values, each with $D_I<3$.
\end{lemma}

\begin{proof}
For $S$ nonabelian of bounded order, $|J|\le TH_1|S|^{TH_1\mathcal E_1}$ by Lemma~\ref{lem:bounded-rank-rep}, and $2g(W)-2\ge2$. Let $A$ be elementary abelian of exponent $p$. With representatives $v_1=v,\ldots,v_{t_0}$ of the $A$-orbits chosen along a spanning tree, \cite[Lemmas~4.2 and~4.4]{companion-decision} give $A=A'A_{v_i}$ with $A'$ generated by at most $dt_0$ elements and $|A_{v_i}|\le d^{t_0-1}$, so that $|A|\le p^{dT}d^{T-1}$, and again $[J:A]\le TH_1$. If $A$ is abelian of prime exponent other than $p$, the action of $A$ on $W$ is tame, and $\Delta_A\ge1/42$ by Lemma~\ref{lem:tame}, since $g(W)\ge2$ by Lemma~\ref{lem:crossing}.

By \eqref{eq:RH}, $\Delta_A=2g(W/A)-2+\sum D_I$ with every $D_I\ge1/2$. If $0<\Delta_A<1/42$, the quotient has genus zero, since in genus one any branch value contributes at least $1/2$ and no branching gives $\Delta_A=0$. Then $\sum D_I=2+\Delta_A<2+1/42$, so there are at most four branch values and each $D_I<3$.
\end{proof}

\subsection{Cross characteristic}\label{subsec:cross}
We first treat simple groups whose defining characteristic differs from that of the curve.

\begin{lemma}\label{lem:cross-char}
In the situation of Lemmas~\ref{lem:bounded-rank-rep}--\ref{lem:small-range} with $s\ne p$, there is an effective uniform positive lower bound for $\Delta_A$.
\end{lemma}

\begin{proof}
We may assume $0<\Delta_A<1/42$. Let $I=P\rtimes C$ be the inertia group at a wild branch value, as in \S\ref{subsec:inertia}. By Lemma~\ref{lem:monomial} the restriction of $\rho$ to $P$ is monomial over an algebraic closure of $E$. The kernel $B$ of the action on the lines of a monomial basis is abelian and normal in $P$, of index $e\le l!$, and it is generated by at most $l$ elements, since its subgroup killed by $p$ embeds in the $p$-torsion of a diagonal torus of rank $l$. By Lemma~\ref{lem:generators}, $P$ is generated by at most $u=l+\lceil\log(l!)\rceil$ elements and $\mu=[C:C']\le p^{u^2}$. Lemma~\ref{lem:local-formula} expresses $D_I$ by \eqref{eq:local}.

The rational number $D_{P/B}$ has denominator dividing $e$, and $D_{P/B}\le D'_P<3\mu$ since $D_I<3$. Moreover $b_B/2\le D_B\le eD'_P\le3e\mu$, since $|B^j|\ge2$ for $j\le b_B$. A tame branch value contributes $1-1/|I|$. Hence $\Delta_A=-2+\sum D_I$ is one of a finite, effectively computable set of rationals minus a bounded number of unit fractions, although $|C'|$ need not be bounded. For a positive rational target $\xi$ and at most $j$ unit fractions, a positive remainder is at least $\xi$ if $j=0$. If $j>0$, either it is at least $\xi/2$ or some denominator $i$ is at most $2j/\xi$. Recurse on $\xi-1/i>0$ with $j-1$ fractions in each of these finitely many cases, and take the minimum with $\xi/2$. This gives the effective lower bound.
\end{proof}

\subsection{Defining characteristic: descent at each branch value}\label{subsec:descent}
In equal characteristic we construct the linear descent required by the local chain condition of \cite{companion-taylor}. The construction is local at a branch value.

\begin{lemma}\label{lem:descent}
Suppose that $s=p$ in Lemma~\ref{lem:bounded-rank-rep} and $0<\Delta_A<1/42$. For each branch value choose a point of $W$ above it, with completed function field $F$ and inertia group $I=P\rtimes C$. There exist a uniformizer $t$ of $F^P=k((t))$ and a valuation-preserving automorphism $\sigma$ of $F$ that preserves $k$, fixes $t$, acts on algebraic constants by the $p^{j_0}$-power map, and satisfies
\[
 1\le j_0\le24a\mathcal E_1,\qquad |C|\mid p^{j_0l!}-1,\qquad
 \rho(\sigma\tau\sigma^{-1})=\Theta\rho(\tau)\Theta^{-1}\quad(\tau\in P)
\]
for a matrix $\Theta\in\GL_l(E)$. The same exponent $j_0$ works at every branch value, although the automorphism may change. The normalized different $D_P$ of $F/F^P$ is less than $3|C|$.
\end{lemma}

\begin{proof}
By \cite[Lemma~3.2]{companion-decision}, $K\cap\overline{\mathbb F}_p=\mathbb F_{p^{a_0}}$ with $a_0\le a$, and some $\gamma\in\Aut(k/K)$ acts on $\overline{\mathbb F}_p$ by the $p^{a_0}$-power map. Take a marked lift of $\gamma$ as in Lemma~\ref{lem:class-map}. It descends to $W$ and to the crossing, fixing $v$ and inducing the same conjugation on $J$ \cite[Lemma~2.9]{companion-decision}. By the proof of Lemma~\ref{lem:bounded-rank-rep}, its conjugation on $J$ has some order $o\le\mathcal E_1$. Its $o$-th power centralizes $J$, hence induces an automorphism of $W/A$ preserving the branch values, and a further $24$-th power fixes each of the at most four branch values. For the chosen point compose this power with an element $\tau_1\in A$ that brings the image of the point back to it, which is possible by transitivity of $A$ on the fibre. This adjustment may depend on the branch value.

The adjusted automorphism, extended to the completion, is the required $\sigma$, with $j_0=24a_0o$. It preserves the valuation and $k$ and normalizes $I$ and its normal Sylow subgroup $P$. On $A$ it acts by conjugation by $\tau_1$, so $\Theta=\rho(\tau_1)$ realizes a \emph{linear} conjugation. Let $\tau_0$ generate $C$. The tangent character of $\sigma\tau_0\sigma^{-1}$ is that of $\tau_0$ raised to the power $p^{j_0}$, as one sees using $\sigma\pi$ as a uniformizer. The character identifies $I/P$ with its image, so by the conjugacy of complements $\sigma\tau_0\sigma^{-1}$ is $P$-conjugate to $\tau_0^{p^{j_0}}$, and therefore $\tau_0$ and $\tau_0^{p^{j_0}}$ are conjugate in $A$. The matrix $\rho(\tau_0)$ is semisimple of exact order $|C|$, since $p\nmid|C|$ and $\rho$ is faithful. Its at most $l$ eigenvalues are permuted by the $p^{j_0}$-power map, so their orders, and hence $|C|$, divide $p^{j_0l!}-1$.

It remains to produce a fixed uniformizer. Let $x_0$ be a rational function on $W/P$ of order one at the image of the point. Its completion there is $F^P$, since $P$ fixes the point. The adjusting element fixes $k(Q)$ pointwise, so on $k(Q)$ the automorphism $\sigma$ acts as a power of the coefficient action. Every element of $k(X)$ has a finite orbit under the coefficient action, since its expression over the model uses finitely many coefficients, each algebraic over $K$. Hence every element of $k(Q)$ has a finite orbit, the translates of the minimal polynomial of $x_0$ over $k(Q)$ form a finite list, and $x_0$ has a finite orbit under $\sigma$. Choose $j_1\ge1$ with $\sigma^{j_1}x_0=x_0$ and put, for $c'\in\mathbb F_{p^{j_0j_1}}$,
\[
 t=\sum_{i=0}^{j_1-1}\sigma^i(c'x_0).
\]
It is fixed by $\sigma$. Writing $\sigma^ix_0=y_ix_0+O(x_0^2)$ with $y_0=1$, the linear coefficient of $t$ is $\sum_iy_ic'^{p^{j_0i}}$, a nonzero polynomial in $c'$ of degree at most $p^{j_0(j_1-1)}<p^{j_0j_1}$. Some $c'$ therefore makes $t$ a uniformizer, and successive expansion of residues gives $F^P=k((t))$. Finally $D_I=1-1/|C|+D_P/|C|$ by \cite[Corollary~9.3]{companion-taylor}, and $D_I<3$ by Lemma~\ref{lem:small-range}.
\end{proof}

\begin{lemma}\label{lem:bounded-rank-gap}
At all crossings of rank bounded by $r_*$ one has $\delta(W,J)\ge c(p,a,d,r_*)>0$.
\end{lemma}

\begin{proof}
After Lemmas~\ref{lem:bounded-rank-rep}--\ref{lem:cross-char} only the situation of Lemma~\ref{lem:descent} remains. At each branch value the extension $F/k((t))$ is totally ramified and Galois with $p$-group $P$, and the restriction of $\rho$ to $P$, the automorphism $\sigma$ and the matrix $\Theta$ satisfy the linear descent hypotheses of \cite[\S1.1]{companion-taylor}, and the residue field $k$ is algebraically closed. The integers $l$, $j_0$ and $|C|$ range over finite sets by Lemmas~\ref{lem:bounded-rank-rep} and~\ref{lem:descent}, while the matrix field and $|P|$ vary, and $D_P=0$ for $P=1$. Each branch value contributes $D_I=1-1/|C|+D_P/|C|$, so $\Delta_A+2$ is a finite sum of terms of this form. By \cite[Theorem~1.2]{companion-taylor} the set of such finite sums satisfies the descending chain condition, and its translate by $-2$ has a least positive element if it has positive elements. This gives a positive lower bound for $\Delta_A$, and $\Delta=\Delta_A/[J:A]\ge\Delta_A/(TH_1)$.
\end{proof}

\section{Proof of the uniform estimates}\label{sec:proof-uniform}

We compare the normalized genus at a crossing with the original generic degree.

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
For a crossing of rank bounded by $r_*$, Lemmas~\ref{lem:crossing} and~\ref{lem:bounded-rank-gap} give the lower bounds for $\delta(W,J)$ and $\delta(W_*,J_*)$. Lemma~\ref{lem:bounded-rank-rep} gives $\ell\le1+\log H_1$, and \eqref{eq:path} then gives $n\le c(p,a,d,r_*)^{-1}\mathcal N\ell^2$, the linear bound.

For the general assertion fix $\varepsilon>0$ and put $\alpha=\varepsilon/(2+2\varepsilon)$. At an arbitrary crossing with nonabelian $S$ apply Theorem~\ref{thm:large-factors} with $n_1=m$, which uses only the graph inequalities of Lemma~\ref{lem:crossing} and the faithful action of $J$ on $W$. With the constants $c_2,c_3$ there, which depend only on $d$ and $T$, it gives for classical $S$ of rank $r\ge12$ over the field parameter $q$
\[
 h\le q^{c_2r},\qquad \delta(W,J)^{-1}\le Tq^{(c_2+144)r},\qquad \log_qm\ge r^2/32-c_2r,
\]
and for alternating $S$ of degree $b\ge10$
\[
 h\le2^{c_3b},\qquad \delta(W,J)^{-1}\le T2^{(c_3+10)b},\qquad \log m\ge(b/2)\log(b/3)-c_3b.
\]
For
\[
 r\ge32\bigl(c_2+(c_2+144)/\alpha\bigr),\qquad b\ge3\cdot2^{2(c_3+(c_3+10)/\alpha)},
\]
together with $r\ge12$ and $b\ge10$, these give $m^\alpha\ge q^{(c_2+144)r}$, respectively $m^\alpha\ge2^{(c_3+10)b}$, hence $h\le m$ and $\delta(W,J)^{-1}\le Tm^\alpha$, uniformly in $q$. By the classification, all remaining simple groups have rank bounded by the larger of these two cutoffs, rounded up, since the exceptional groups have rank at most eight. For them we use Lemmas~\ref{lem:bounded-rank-rep} and~\ref{lem:bounded-rank-gap} with this value of $r_*$. In both regimes
\[
 \delta(W,J)^{-1}\ll_{p,a,d,\varepsilon}m^\alpha,\qquad \ell^2\ll_{p,a,d,\varepsilon}m^\alpha,
\]
since $(1+\log m)^2/m^\alpha$ is bounded for $m\ge1$. Substituting in \eqref{eq:path} for the crossing, viewed as a normal orbit graph of the original graph, yields
\[
 n\ll_{p,a,d,\varepsilon}\mathcal Nm^{2\alpha}\le\mathcal Nn^{2\alpha}.
\]
Since $1/(1-2\alpha)=1+\varepsilon$, this proves the size bound, and then $\delta(W,J)^{-1}\ll m^\alpha\le n^\alpha\ll\mathcal N^{\alpha(1+\varepsilon)}=\mathcal N^{\varepsilon/2}$. Lemma~\ref{lem:crossing} transfers this bound to the starting graph. For $n>T$ the original graph is a starting graph, so a crossing always exists for the size argument, and for $n\le T$ we use $\mathcal N\ge2$. Lemma~\ref{lem:class-map} bounds the special classes by $n$, and Lemma~\ref{lem:different-sum} gives $\mathcal N\le(2+4d^2)(1+g)$.
\end{proof}

\section{Effective bounds}\label{sec:effective}

We give effective bounds in both characteristics. In positive characteristic we obtain explicit exponents by estimating the contributions of individual inertia groups. We use the setting of \S\ref{subsec:setting} with $\chi$ equal to $0$ or $p$.

\begin{theorem}\label{thm:effective}
Suppose that the class of a geometric generic point is finite, of size $n$. Then every class over every algebraically closed extension of $k$ has at most $n$ points. For $\chi=p>0$ put
\[
 \nu=\begin{cases}7/4&p=3,\\5/3&p=2,\\8/5&p\ge5.\end{cases}
\]
Then $n\le C\mathcal N^\nu$ and $\delta(W_*,J_*)^{-1}\le C\mathcal N^{\nu-1}$. In characteristic zero $n\le C\mathcal N(1+\log\mathcal N)^2$ and $\delta(W_*,J_*)^{-1}\le42$. The assertions on $\delta(W_*,J_*)$ concern every starting graph with more than $T$ vertices. The constants $C$ and $T$ are effective in $\chi,a,d$, and \eqref{eq:bound-p} and \eqref{eq:bound-0} below give integer bounds in terms of $\chi,a,d,g,R$ alone. The bounds remain valid when $g$ and $R$ are replaced by integer upper bounds. In the growth estimates one may use $1+g$ in place of $\mathcal N$ after adjusting the constants.
\end{theorem}

The constructions of \S\ref{subsec:class-map} hold in characteristic zero as well. They require only a finite geometric generic class, finite separable projections on the normalized moves, and a coefficient action preserving their set. In characteristic zero the coefficient action fixes $K$, and Theorem~\ref{thm:threshold} applies with $\chi=0$. For $n\le T$ the size bound holds trivially and there may be no starting graph with more than $T$ vertices. As in Section~\ref{sec:crossings}, all quotients are formed with the full permutation kernels.

We reduce the size estimate to a bound for a vertex stabilizer and a lower bound for the normalized genus at a crossing. The threshold $T=T_\chi(a,d)$ of Theorem~\ref{thm:threshold} ensures that the quotient curve at a crossing has genus at least two.

\begin{lemma}\label{lem:effective-crossing}
Assume that $n$ is finite and fix a starting graph with more than $T$ vertices. Its crossing is a starting graph with faithful group $J$ on $m>T$ vertices and curve $W$ of genus at least two, and $A=S^\kappa\triangleleft J$ is a power of a finite simple group, minimal normal under the group generated by $J$ and the marked lifts, such that
\begin{equation}\label{eq:effective-path}
 \begin{gathered}
 t_0\le T,\quad [J:A]=\frac{t_0h}{|A\cap H|}\le Th,\quad |A|\le mh\le nh,\\
 0<\Delta\le\delta(W_*,J_*),\qquad n\Delta\le2g-2+\tfrac12R\ell(\ell-1)\le\mathcal N\ell^2.
 \end{gathered}
\end{equation}
If $n>T$, the original graph is a starting graph with more than $T$ vertices.
\end{lemma}

\begin{proof}
This is Lemmas~\ref{lem:crossing} and~\ref{lem:path-comparison}, whose proofs hold in every characteristic, applied to the crossing as a normal orbit graph of the original graph. The original graph has $n$ vertices.
\end{proof}

\begin{lemma}\label{lem:dichotomy}
Let $b_d\ge\max(60,d)$ be the cutoff of \cite[\S4.2]{companion-decision}, enlarged so as to bound the orders of all sporadic groups and of the simple derived groups in the table of Lemma~\ref{lem:lie-models}. Let $c_2,c_3,r_0,b_0$ be the constants of Theorem~\ref{thm:large-factors} with padding $\beta=b_d$, and $\mathcal D$ and $M_l$ those of Theorem~\ref{thm:stabilizer}. Put
\[
 l_0=\max(248,2r_0+1),\qquad H_0=\mathcal D\bigl(\max\{M_{l_0},b_0!,2^{200}\}\bigr),\qquad \iota_0=TH_0,\qquad \ell_0=1+\lceil\log H_0\rceil.
\]
At a crossing as in Lemma~\ref{lem:effective-crossing} with $S$ classical of absolute rank $r\ge r_0$ or alternating of degree $b\ge b_0$,
\begin{equation}\label{eq:large}
 h\le n,\qquad \Delta^{-1}\le Tn^{1/8},\qquad n\le(256T\mathcal N)^{4/3}.
\end{equation}
Otherwise $h\le H_0$ and $[J:A]\le \iota_0$.
\end{lemma}

\begin{proof}
The hypotheses of Theorem~\ref{thm:large-factors} hold by Lemma~\ref{lem:effective-crossing} with $n_1=n\ge m$, and \eqref{eq:effective-path} implies \eqref{eq:comparison}. Theorem~\ref{thm:large-factors}(3) and Proposition~\ref{prop:comparison} give \eqref{eq:large}. In all other cases Theorem~\ref{thm:stabilizer} gives $h\le\mathcal D(1)$ for elementary abelian $A$, and $h\le\mathcal D(|S|)$ or $h\le\mathcal D(M_l)$ for nonabelian $S$, the latter when $S$ embeds in $\PGL_{l'}$ for some $l'\le l$. The bound $\mathcal D(|S|)\le\mathcal D(b_0!)$ covers the alternating groups of degree less than $b_0$, and $\mathcal D(b_d)\le\mathcal D(M_{l_0})$ covers the sporadic groups and the simple derived groups of the table. The remaining groups are of Lie type of rank less than $r_0$ outside the table, and they embed in $\PGL_{l_0}$ over the algebraic closure of the defining field by the argument in the proof of Lemma~\ref{lem:bounded-rank-rep} with $r_*=r_0$. Theorem~\ref{thm:stabilizer} allows embeddings over any field. Finally $[J:A]\le Th\le \iota_0$.
\end{proof}

\section{Arithmetic and tame bounds}\label{sec:arith}

We bound the cyclic sections that admit arithmetic lifts and apply the bounds to tame ramification. Throughout, $\chi=p>0$.

\begin{lemma}\label{lem:arith}
In the setting of Lemma~\ref{lem:effective-crossing} assume $h\le H_0$, and put
\[
 \mathcal E_0=H_0!\,d!\,H_0^d,\qquad \kappa_0=\iota_0\mathcal E_0,\qquad
 B_*=\max\{p,\ p^{2a\mathcal E_0}-1,\ 24E_p(24a\mathcal E_0)\}.
\]
If $A$ is elementary abelian then $\Delta^{-1}\le\max(42\iota_0,\iota_0p^{dT}d^{T-1})$. Otherwise $\kappa\le\kappa_0$, and for every subgroup $S_1\le S$ with a cyclic quotient of order prime to $p$ and greater than $B_*$,
\begin{equation}\label{eq:cyclic-gap}
 \Delta^{-1}\le6\iota_0[S:S_1].
\end{equation}
\end{lemma}

\begin{proof}
If $A$ is elementary abelian of exponent different from $p$, Lemma~\ref{lem:tame} applied to $W$ and $A$ gives $\Delta=\Delta_A/[J:A]\ge1/(42\iota_0)$. In exponent $p$ the proof of Lemma~\ref{lem:small-range} gives $|A|\le p^{dT}d^{T-1}$, and $[J:A]\le \iota_0$ and $2g(W)-2\ge2$.

The marked lifts of all elements of $\Aut(k/K)$, with their coefficient automorphisms, form a group that maps onto $\Aut(k/K)$. As in the proof of Lemma~\ref{lem:bounded-rank-rep}, it induces at most $\mathcal E_0$ conjugations on $J$. The kernel of this conjugation action therefore projects onto a subgroup $\mathcal A_0$ of $\Aut(k/K)$ of index at most $\mathcal E_0$, and every element of $\mathcal A_0$ has a marked lift centralizing $J$. For nonabelian $S$, the argument in the proof of Lemma~\ref{lem:bounded-rank-rep}, with the minimality of Lemma~\ref{lem:effective-crossing}, gives $\kappa\le[J:A]\mathcal E_0\le\kappa_0$.

Let $J_2\triangleleft J_1\le J$ with $J_1/J_2$ cyclic of order $M'>B_*$. The centralizing lifts descend to $W/J_2$ and centralize the action of $J_1/J_2$ there, which is faithful by the fixed-field theorem. Suppose first that $W/J_2$ has genus zero. A nonidentity projectivity of finite order is either unipotent of order $p$ or diagonalizable, and in the second case its two fixed points have multipliers that are primitive roots of unity of its order. As $M'>B_*\ge p$, a generator of $J_1/J_2$ is of the second kind. The centralizing semilinear lifts preserve the unordered pair of multipliers, so a multiplier has at most $2\mathcal E_0$ conjugates under $\Aut(k/K)$, and \cite[Lemma~3.2]{companion-decision} gives $M'\le Z_p(2\mathcal E_0)=p^{2a\mathcal E_0}-1$, a contradiction.

Suppose next that $W/J_2$ has genus one. Choose an origin over $k$ and a model over the prime field adjoined with the $j$-invariant, which is a constant model when the $j$-invariant is constant. Every automorphism of the curve is a translation followed by an automorphism fixing the origin, since composing with the translation that moves the image of the origin back gives a morphism fixing the origin, which is an isomorphism of groups \cite[III, Theorem~4.8]{S}. The same holds for isomorphisms between elliptic curves. The automorphisms fixing the origin form a group of order at most $24$ \cite[III, Theorem~10.1]{S}, so the translations meet the cyclic group $J_1/J_2$ in a subgroup of index at most $24$. By \cite[Lemma~3.3]{companion-decision}, a torsion point of such a model over a field of total degree $u$ over $\Fpr(\mathbf t)$ has order at most $E_p(u)$. For $\gamma\in\mathcal A_0$ the centralizing lift fixes the $j$-invariant, and on the chosen model it differs from the coefficient action of $\gamma$ by a translation and one of at most $24$ automorphisms fixing the origin. Conjugation acts on translations independently of the translation part, so the $\mathcal A_0$-orbit of the point generating the translations in $J_1/J_2$ has at most $24$ elements. The tuple consisting of the $j$-invariant, the coefficients of the model and this point therefore has at most $24\mathcal E_0$ conjugates under $\Aut(k/K)$. By \cite[Lemma~3.2]{companion-decision}, a common power of Frobenius on the whole tuple puts it over a field of total degree at most $24a\mathcal E_0$ over $\Fpr(\mathbf t)$, preserving the order of the point and the constancy of the model. Hence $M'\le24E_p(24a\mathcal E_0)$, again a contradiction.

Consequently $g(W/J_2)\ge2$. For \eqref{eq:cyclic-gap} take $J_1=S_1\times S^{\kappa-1}$ and $J_2$ the kernel of the given cyclic quotient of $S_1$, extended trivially. This cyclic action is tame, so Lemma~\ref{lem:tame} gives $|J_1/J_2|\le6(2g(W/J_2)-2)$, and the Riemann--Hurwitz formula gives $2g(W)-2\ge|J_2|(2g(W/J_2)-2)$. Thus $\Delta^{-1}\le6[J:J_1]\le6\iota_0[S:S_1]$.
\end{proof}

\begin{lemma}\label{lem:abelian}
If $J_2\triangleleft J_1\le J$ with $J_1/J_2$ abelian and $g_2=g(W/J_2)\ge2$, then $\Delta^{-1}\le6[J:J_1]$. Hence \eqref{eq:cyclic-gap} holds for a cyclic quotient of $S_1$ of any order greater than $B_*$, under the hypotheses of Lemma~\ref{lem:arith}.
\end{lemma}

\begin{proof}
The theorem of Nakajima \cite{Nak}, as stated by Giulietti and Korchm\'aros \cite[\S2, immediately after (5)]{GK}, bounds the order of an abelian group of automorphisms of a smooth projective irreducible curve of genus $g_2\ge2$ over an algebraically closed field of positive characteristic by $4g_2+4$, and by $4g_2+2$ for $p=2$. The action of $J_1/J_2$ on $W/J_2$ is faithful by the fixed-field theorem. Thus $|J_1/J_2|\le4g_2+4\le6(2g_2-2)$, the difference being $8(g_2-2)$. The Riemann--Hurwitz formula for the separable map $W\to W/J_2$ of degree $|J_2|$ gives
\[
 \Delta\ge\frac{2g_2-2}{[J:J_2]}\ge\frac{|J_1/J_2|}{6[J:J_1]\,|J_1/J_2|}=\frac1{6[J:J_1]}.
\]
For the last assertion use the subgroups of Lemma~\ref{lem:arith}. The exclusion of genera zero and one for cyclic quotients of order greater than $B_*$ was proved there without using that the order is prime to $p$.
\end{proof}

\section{Cross characteristic and the normalization of jumps}\label{sec:cross-effective}

We estimate the local contributions when the defining characteristic of $S$ differs from that of the curve.

\begin{lemma}\label{lem:cross-effective}
Let a finite group act faithfully on a smooth projective connected curve of genus at least two over an algebraically closed field of characteristic $p>0$. Suppose that each wild inertia group $P$ has an abelian normal subgroup generated by at most $u_0\ge1$ elements and of index at most $e_0\ge1$. Then the normalized genus is at least the computable number $\eta>0$ defined below. In particular, at a crossing outside \eqref{eq:large} with $S$ of Lie type in defining characteristic $s\ne p$ and not in the table of Lemma~\ref{lem:lie-models},
\[
 \Delta^{-1}\le \iota_0/\eta,\qquad\text{with}\quad e_0=(l_0!)^{\kappa_0},\quad u_0=l_0\kappa_0.
\]
\end{lemma}

We define $\eta$. Put $u=u_0+\lceil\log e_0\rceil$. The tame entry is $(1,1)$, and the wild entries are
\[
 \Bigl(1+\frac{x'/e-1+1/e+j'}{\mu},\ 1+j'\Bigr),\qquad
 1\le e\le e_0,\quad 1\le\mu\le p^{u^2},\quad 0\le x'\le3e\mu,\quad 0\le j'\le6e\mu,
\]
with all parameters integers. For each list of at most four entries, with repetition, let $\xi$ be the sum of the first coordinates minus two and $j$ the sum of the second coordinates, and retain the lists with $\xi>0$. Define recursively
\[
 \eta_0(\xi)=\xi,\qquad
 \eta_j(\xi)=\min\Bigl(\{\xi/2\}\cup\bigl\{\eta_{j-1}(\xi-1/i):i\in\mathbb Z,\ 1\le i\le2j/\xi,\ 1/i<\xi\bigr\}\Bigr)\quad(j>0),
\]
and let $\eta$ be the minimum of $1/42$ and all the $\eta_j(\xi)$. The recursion terminates and its values are positive rationals. A positive remainder obtained from $\xi$ by subtracting at most $j$ unit fractions is at least $\eta_j(\xi)$: if it is less than $\xi/2$, some subtracted term is at least $\xi/(2j)$ and less than $\xi$, and we subtract it first and use induction.

\begin{proof}[Proof of Lemma~\ref{lem:cross-effective}]
By \eqref{eq:RH} the normalized genus is $2g_0-2+\sum D_I$, where $g_0$ is the genus of the quotient. As in the proof of Lemma~\ref{lem:small-range}, if it is less than $1/42$ then the quotient is rational, there are at most four terms, and each is less than $3$. A tame term equals $1-1/|I|$.

At a wild branch value write $I=P\rtimes C$ as in \S\ref{subsec:inertia}, and let $B\triangleleft P$ be as in the hypothesis, of index $e\le e_0$. By Lemma~\ref{lem:generators}, $P$ is generated by at most $u$ elements. Since $e\le e_0\le2^{u-1}\le p^{u-1}$ and $u(u+1)/2+u-1\le u^2$ for every integer $u\ge1$, that lemma gives
\begin{equation}\label{eq:gen-bound-wild}
 \mu\le p^{u(u+1)/2},\qquad e\mu\le p^{u^2}.
\end{equation}
Lemma~\ref{lem:local-formula} gives \eqref{eq:local}. By the tower formula $D'_P<3\mu$ as in the proof of Lemma~\ref{lem:cross-char}, the integer $x'=eD_{P/B}$ is at least $e-1$, and $D_B\ge b_B/2$. Hence
\[
 x'+b_B/2\le3e\mu,\qquad b_B\le b'\coloneqq x'-e+1+b_B\le6e\mu.
\]
The positive part of \eqref{eq:local} is $1+b'/(e\mu)$, and at most $1+b_B\le1+b'$ unit fractions are subtracted from it. By \eqref{eq:gen-bound-wild} the parameters $(e,\mu,x',j')=(1,e\mu,0,b')$ are admissible and give a wild entry with exactly this positive part and an allowance of $1+b'$ unit fractions. Summing over the branch values, the target $\xi$ is positive because the normalized genus is, and the recursion gives the claimed lower bound.

For the application to the crossing, apply this to the action of $A$ on $W$. Let $P\le A$ be a wild inertia group. Lift the product of the projective models of the $\kappa$ factors given by Lemma~\ref{lem:dichotomy} to matrices of determinant one, taking the full inverse image of $P$. It is finite, since the scalar kernels are finite, and a Sylow $p$-subgroup of it maps onto $P$. By Lemma~\ref{lem:monomial} its representations on the factors are monomial after separate changes of basis, since $s\ne p$. The common kernel of the permutations of the basis lines is diagonal and abelian of index at most $(l_0!)^\kappa$. It lies in a product of at most $l_0\kappa$ finite cyclic $p$-groups, so it is generated by at most $l_0\kappa$ elements, as one sees by projecting successively onto the coordinates. Its image is an abelian normal subgroup of $P$ with no larger index or number of generators. Lemma~\ref{lem:arith} gives $\kappa\le\kappa_0$, and dividing the lower bound $\eta$ for $\Delta_A$ by $[J:A]\le \iota_0$ proves the application.
\end{proof}

\section{Defining characteristic}\label{sec:defining-effective}

We use parabolic subgroups to bound the contribution in defining characteristic. The choice of parabolic determines the exponent in the final estimate.

\begin{lemma}\label{lem:parabolic}
Let $S$ be a simple group of Lie type given by a model of Lemma~\ref{lem:lie-models} outside the table, with absolute rank $r$, $N_+=|\Phi^+|$, absolute Weyl group $\mathcal W$ and scale $\lambda\ge2$. For one orbit $O$ of the Steinberg permutation of the diagram nodes, let $\Phi_0$ be the root system of the remaining diagram and $\varrho=N_+-|\Phi_0^+|$. There is a subgroup $S_1\le S$ with
\begin{equation}\label{eq:parabolic}
 [S:S_1]\le|\mathcal W|\lambda^\varrho,\qquad |S|\ge\frac{\lambda^{\dim\mathbf G}}{2^r(r+4)},\qquad
 S_1\twoheadrightarrow\mathbb Z/M',\quad M'\ge\frac{\lambda^{|O|}-1}{r+4},
\end{equation}
where $M'$ is prime to the defining characteristic.
\end{lemma}

\begin{proof}
Apply Lemmas~\ref{lem:parabolic-index} and~\ref{lem:cyclic-quotient} with $\mathcal I$ the complement of $O$, so that $N_{\mathcal I}=|\Phi_0^+|$. The cyclic quotient has order $(\lambda^{|O|}-1)/|\psi(Z_{\mathcal F})|$, which is prime to $s$, and $|\psi(Z_{\mathcal F})|\le r+4$. The lower estimate for $M'$ alone forces $M'>B_*$ exactly when $\lambda^{|O|}>1+(r+4)B_*$.
\end{proof}

\begin{lemma}\label{lem:exponent}
In defining characteristic $p$ put $\theta=1-1/\nu$, that is, $\theta=3/7,2/5,3/8$ for $p=3,2,\ge5$. The orbit in Lemma~\ref{lem:parabolic} can be chosen with $\varrho/\dim\mathbf G\le\theta$.
\end{lemma}

\begin{proof}
Choose the orbits of Lemma~\ref{lem:deletions}. Then Corollary~\ref{cor:exponents} gives $\varrho/\dim\mathbf G\le\theta$.
\end{proof}

\section{Explicit constants and the small parameter ranges}\label{sec:constants}

We combine the estimates with integer thresholds that also cover the bounded ranges of field size and rank.

\begin{lemma}\label{lem:bound-p}
Let $\chi=p>0$. Use the preceding constants, the number $\eta$ of Lemma~\ref{lem:cross-effective} for the parameters displayed there, and $\lambda_0=2+(r_0+4)B_*$. Let $V_0$ be the largest order of an irreducible Weyl group of rank at most $r_0$, and let $\mathcal S_0$ bound $b_0!$, the orders of the sporadic groups, of the simple derived groups in the table of Lemma~\ref{lem:lie-models}, and of the groups of Lie type of rank at most $r_0$ with $\lambda\le\lambda_0$. Put
\[
 C_{\rm num}=\max\bigl\{42\iota_0,\ \iota_0p^{dT}d^{T-1},\ \iota_0\mathcal S_0^{\kappa_0},\ \iota_0/\eta,\ 6\iota_0V_02^{r_0}(r_0+4)H_0\bigr\}.
\]
Then
\begin{equation}\label{eq:bound-p}
 n\le N\coloneqq\Bigl\lceil\max\bigl\{T,\ (256T\mathcal N)^{4/3},\ (C_{\rm num}\ell_0^2\mathcal N)^\nu\bigr\}\Bigr\rceil.
\end{equation}
\end{lemma}

One may take for $\mathcal S_0$ the maximum of $b_0!$, $b_d$ and the orders of the simply connected groups in \cite[Table~1.3]{GM} for the finitely many types and parameters in question, enumerating prime powers up to $\lambda_0$ and the parameters of the Suzuki and Ree groups up to $\lambda_0^2$. Alternatively, the order formula of Lemma~\ref{lem:parabolic-index} bounds each such order by $V_0(\lambda_0+1)^{2N_++r}$, by bounding the determinant by $(\lambda_0+1)^r$ and each term of $\Sigma_\Pi$ by $\lambda_0^{N_+}$.

\begin{proof}
If $n\le T$ there is nothing to prove. Otherwise apply Lemma~\ref{lem:effective-crossing} to any starting graph with more than $T$ vertices. In the case \eqref{eq:large} we have $\Delta^{-1}\le Tn^{1/8}\le T(256T\mathcal N)^{1/6}$. Outside \eqref{eq:large} we show $\Delta^{-1}\le C_{\rm num}n^\theta$. The first two entries of $C_{\rm num}$ cover elementary abelian $A$ by Lemma~\ref{lem:arith}. For nonabelian $S$ of order at most $\mathcal S_0$, Lemma~\ref{lem:arith} gives $|J|\le \iota_0\mathcal S_0^{\kappa_0}$, and $2g(W)-2\ge2$. The remaining cases are groups of Lie type of rank at most $r_0$ with $\lambda>\lambda_0$. In cross characteristic Lemma~\ref{lem:cross-effective} covers them by the fourth entry. In defining characteristic Lemmas~\ref{lem:parabolic} and~\ref{lem:exponent} give a quotient of order prime to $p$ and greater than $B_*$, since $(\lambda^{|O|}-1)/(r+4)>B_*$. Then \eqref{eq:cyclic-gap}, \eqref{eq:parabolic} and $|S|\le|A|\le nH_0$ give
\begin{equation}\label{eq:defining-gap}
 \Delta^{-1}\le6\iota_0|\mathcal W|\lambda^\varrho
 \le6\iota_0|\mathcal W|\bigl(2^r(r+4)H_0n\bigr)^{\varrho/\dim\mathbf G}
 \le6\iota_0V_02^{r_0}(r_0+4)H_0n^\theta,
\end{equation}
the fifth entry. Outside \eqref{eq:large} we have $\ell\le \ell_0$, so \eqref{eq:effective-path} gives $n^{1-\theta}\le C_{\rm num}\ell_0^2\mathcal N$. Thus
\begin{equation}\label{eq:bound-p-gap}
 n\le(C_{\rm num}\ell_0^2\mathcal N)^\nu,\qquad
 \Delta^{-1}\le C_{\rm num}(C_{\rm num}\ell_0^2\mathcal N)^{\nu-1}.
\end{equation}
This proves \eqref{eq:bound-p}. Since $\delta(W_*,J_*)^{-1}\le\Delta^{-1}$, $4/3\le\nu$ and $1/6\le\nu-1$, the growth estimates of Theorem~\ref{thm:effective} follow, for example with $C$ the maximum of $T$, $(256T)^{4/3}$, $T(256T)^{1/6}$, $(C_{\rm num}\ell_0^2)^\nu$ and $C_{\rm num}(C_{\rm num}\ell_0^2)^{\nu-1}$.
\end{proof}

\begin{lemma}\label{lem:bound-0}
Let $\chi=0$. Then
\begin{equation}\label{eq:bound-0}
 n\le N\coloneqq\max\bigl\{T,\ \lceil42\mathcal N(\ell_0+\lceil\log N_1\rceil)^2\rceil\bigr\},\qquad
 N_1=\bigl\lceil(10752\mathcal N\ell_0^2)^{8/7}\bigr\rceil.
\end{equation}
\end{lemma}

\begin{proof}
Suppose that $n>T$. Every crossing is tame, so $\delta(W_*,J_*)^{-1}\le\Delta^{-1}\le42$ by Lemmas~\ref{lem:effective-crossing} and~\ref{lem:tame}. Lemma~\ref{lem:dichotomy} gives $h\le\max(H_0,n)$, whatever the characteristic of the matrix models. Thus \eqref{eq:effective-path} gives
\[
 n\le42\mathcal N(\ell_0+\log n)^2\le42\mathcal N\ell_0^2(1+\log n)^2.
\]
By \eqref{eq:log-square}, $(1+\log n)^2\le256n^{1/8}$, so $n^{7/8}\le10752\mathcal N\ell_0^2$ and $n\le N_1$. Substituting $N_1$ in the first logarithm proves \eqref{eq:bound-0}. Since $\lceil\log N_1\rceil\le2+(8/7)\log(10752\ell_0^2)+(8/7)\log\mathcal N$, this gives the growth estimate of Theorem~\ref{thm:effective}. If $R=0$, \eqref{eq:effective-path} gives the stronger bound $n\le\max(T,42(2g-2))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:effective}]
By Lemma~\ref{lem:class-map} the geometric generic size bounds every class. Lemma~\ref{lem:effective-crossing} compares the normalized genus of each starting graph with that of its crossing, and Lemmas~\ref{lem:bound-p} and~\ref{lem:bound-0} give the stated bounds in positive characteristic and in characteristic zero, including the range below the threshold. The integer bounds are increasing in $g$ and $R$, so they remain valid for upper bounds. By Lemma~\ref{lem:different-sum} we may take $\mathcal N\le(2+4d^2)(1+g)$. In characteristic zero we also use
\[
 1+\log(w(1+g))\le(1+\log w)(1+\log(1+g))\qquad(w\ge1)
\]
with $w=2+4d^2$. Thus in all cases $\mathcal N$ may be replaced by $1+g$ after adjusting the constants.
\end{proof}

All the cutoffs can be evaluated by integer comparisons. For positive integers $y_1,y_2,i,j$, the ceiling of $(y_1/y_2)^{i/j}$ is the least integer $t'$ with $t'^jy_2^i\ge y_1^i$, and integral upper and lower approximations of binary logarithms are found by comparison with powers of two. It therefore suffices to know $\chi,a,d$ and integer upper bounds for $g$ and $R$. For moves given by explicit equations, let $N$ be the bound of Lemma~\ref{lem:bound-p} or~\ref{lem:bound-0}. If a class has more than $N$ points, a first edge leaving each proper ball gives at least $N+1$ points within radius $N$ of a common start, and conversely such a witness contradicts the bound, which holds whenever the classes are finite. The test for $N+1$ distinct points reachable by words of length at most $N$ from a common start is therefore a decision procedure for uniform finiteness. It is the test of \cite[Proposition~2.4]{companion-decision} applied with this $N$, and it uses only arithmetic and equality in the coefficient field by \cite[Lemma~2.1]{companion-decision}.

\end{document}